\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage{xcolor,tikz,caption,needspace}
\definecolor{inkB}{HTML}{16374E}
\definecolor{accentB}{HTML}{00665E}
\definecolor{lightB}{HTML}{E1F2EE}
\definecolor{rustB}{HTML}{9A401E}
\definecolor{paleB}{HTML}{FCEBDD}
\definecolor{coolB}{HTML}{EAF0F6}
\tikzset{arrowB/.style={->,>=stealth,draw=inkB,semithick},
 stateB/.style={draw=inkB,line width=.65pt,rounded corners=2pt,fill=white,
 minimum width=18mm,minimum height=7mm,inner sep=1pt,text=inkB},
 tagB/.style={fill=white,inner sep=1.2pt,text=inkB,font=\small},
 smallB/.style={font=\small\sffamily,text=inkB,inner sep=1pt}}
\definecolor{linkblue}{RGB}{20,65,112}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksnumbered=true,
  pdftitle={Tight bounds for the sensitivity of BWT runs under a single edit},
  pdfauthor={Shunsuke Inenaga}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\BWT}{\mathop{\rm BWT}\nolimits}
\newcommand{\LF}{\mathop{\rm LF}\nolimits}
\newcommand{\occ}{\mathop{\rm occ}\nolimits}
\newcommand{\runs}{\mathop{\rm runs}\nolimits}
\newcommand{\rc}{r_{\rm cyc}}
\newcommand{\rs}{r_{\$}}
\newcommand{\zero}{\mathtt{0}}
\newcommand{\one}{\mathtt{1}}
\newcommand{\bits}[1]{\mathtt{#1}}
\newcommand{\res}[2]{\langle #1\rangle_{#2}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title{\vspace{-1.5em}\bfseries Tight bounds for the sensitivity of BWT runs\\ under a single edit}
\author{Shunsuke Inenaga\\[2pt]\small Department of Informatics, Kyushu University, Japan}
\date{}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}{1.8ex plus .5ex minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}{-2.4ex plus -.6ex minus -.2ex}{.95ex plus .15ex}{\normalfont\large\bfseries}}
\makeatother
\maketitle
\begin{abstract}
Let $r(T)$ denote the number of runs in the Burrows--Wheeler
transform (BWT) of a string $T$. In this paper, we study the
worst-case multiplicative and additive sensitivities of $r$ under
a single-character insertion, deletion, or substitution. We fix both
the length $n$ of $T$ and the number $r=r(T)$ of runs before the edit.
For each of the three edit operations, we show that the multiplicative
sensitivity is $\Theta(\log n/\log r)$ even over a binary alphabet.
This answers two open questions posed by Giuliani et al.\
[Theory Comput. Syst., 2025]. We also show that, for $r\le n-2$,
the additive sensitivity over an alphabet of size at least $17$ is
$\Theta(\min\{r\log n/\log r,\,\sqrt{n-r}+\log n,\,n-r\})$.
The upper bound holds for any alphabet and is tight even over a
binary alphabet if $n-r\ge14\sqrt{r\log_2 r}$. These results hold
with and without an endmarker for all sufficiently large $n$ and
every $r$ attainable by a non-unary string of length $n$. For each
lower bound, we can perform all three edits at the same position
in the same string, within its last three characters.
\end{abstract}

\section{Introduction}
The Burrows--Wheeler transform (BWT) of a string $T$ is obtained by
sorting all cyclic rotations of $T$ in lexicographic order and
concatenating their last characters in this order~\cite{BW}.
A \emph{run} is a maximal sequence of consecutive occurrences of
the same character.
The size of the run-length encoded BWT (RLBWT) of $T$, namely, the
number $r(T)$ of runs in the BWT of $T$, is a measure of the
repetitiveness of $T$. For instance, the space requirements of
several text indexes for repetitive strings are expressed in terms
of $r(T)$~\cite{GNP}.

Let $T'$ be a string obtained from $T$ by a single-character edit
operation. How large can $r(T')$ be compared with $r(T)$?
Akagi, Funakoshi, and Inenaga~\cite{AFI} studied two versions of
this question for string compressors and repetitiveness measures.
The \emph{multiplicative sensitivity} and the \emph{additive
sensitivity} of $r$ measure the worst-case ratio $r(T')/r(T)$ and
the worst-case increase $r(T')-r(T)$, respectively.

Let $n=|T|$ and $r=r(T)$. For $r\ge2$, Akagi et al.~\cite{AFI}
showed that $r(T')/r=O(\log n\log r)$, using the relation between
$r$ and substring complexity due to Kempa and Kociumaka~\cite{KK}.
For each of insertion, deletion, and substitution, Giuliani et
al.~\cite{GILPST,GILRSU} showed that there exists a family of strings
$T$ with $r=O(1)$ and $r(T')=\Theta(\log n)$. Their construction
uses Fibonacci words and attains the upper bound for infinitely
many input lengths when $r$ is constant. See also the survey by Fici et
al.~\cite{Fici}.

For $r=\omega(1)$, Giuliani et al.~\cite[Section~6]{GILRSU} posed
two questions. Can a single edit increase $r$ by a factor of
$\Omega(\log n)$? Can it increase $r$ by $\omega(r)$ runs?
They also showed that a single edit can increase $r$ by
$\Theta(\sqrt n)$. Kociumaka~\cite{Koc} outlined a proof of a matching
$O(\sqrt n)$ upper bound.

In this paper, we give tight bounds on both sensitivities as
functions of $n$ and $r$. In particular, we answer the first
question in the negative and the second in the affirmative.
\Needspace{10\baselineskip}
\subsection{Multiplicative sensitivity}
Let $\Sigma$ be an ordered alphabet of size at least two. For any
nonempty string $T$ over $\Sigma$, let
\[
 \rc(T)=\runs(\BWT(T))\quad\mbox{and}\quad \rs(T)=\rc(T\$),
\]
where $\runs(S)$ denotes the number of runs in $S$, and $\$$ is a
unique endmarker lexicographically smaller than any character in
$\Sigma$. We consider runs in the linear order of the BWT.
We do not merge the first and last runs.
We use $r(T)$ to denote either $\rc(T)$ or $\rs(T)$.
Both of our main results hold for either choice.
The endmarker is never edited and is excluded from $n=|T|$.

We say that $r$ is \emph{feasible} for $n$ if there exists a
non-unary string $T\in\Sigma^n$ with $r(T)=r$, where a non-unary
string contains at least two distinct characters. We deal with
unary strings separately. All logarithms are to base two unless
otherwise stated.

Let $\mathcal E_{\mathrm{ins}}(T)$, $\mathcal E_{\mathrm{del}}(T)$,
and $\mathcal E_{\mathrm{sub}}(T)$ denote the sets of strings obtained
from $T$ by a single-character insertion, deletion, and substitution,
respectively, over $\Sigma$. A substitution changes the character.
For $\circ\in\{\mathrm{ins},\mathrm{del},\mathrm{sub}\}$, we define
the multiplicative sensitivity of $r$ by
\[
 \mathrm{MS}_\circ(n,r)=
 \max_{\substack{T\in\Sigma^n,\ r(T)=r\\ T'\in\mathcal E_\circ(T)}}
              \frac{r(T')}{r(T)} .
\]
Here the maximum is taken over strings with exactly $r$ BWT runs.
\Needspace{6\baselineskip}
\begin{theorem}[Multiplicative sensitivity]\label{thm:main}
For any sufficiently large $n$, any feasible $r$, and any
$\circ\in\{\mathrm{ins},\mathrm{del},\mathrm{sub}\}$, we have
\[
              \mathrm{MS}_\circ(n,r)=\Theta\!\left(\frac{\log n}{\log r}\right).
\]
\end{theorem}

The constants in the above bound are absolute. For unary strings,
we have $\rc(T)=1$ and $\rs(T)=2$, and the multiplicative sensitivity
is $\Theta(1)$ for each operation.

\paragraph{A common string and position for the three operations.}
For any pair $(n,r)$ in Theorem~\ref{thm:main}, there exist a string
$T=UaV\in\Sigma^n$ with $r(T)=r$ and $|V|\le2$, and a character
$b\in\Sigma$ with $b\ne a$, such that the lower bound holds for
all three strings $UbaV$, $UV$, and $UbV$. Namely, we insert $b$
immediately before $a$, delete $a$, or substitute $b$ for $a$,
respectively. Table~\ref{tab:site} illustrates the three operations at position 32.

\begin{table}[!htb]
\centering
\caption{Let $T=U\zero\one$, where $U=\bits{0100101001001010010100100101001}$.
We insert $\one$ before the last $\zero$, delete this $\zero$, or replace it by
$\one$. Figure~\ref{fig:rows} shows the substitution with an endmarker.}\label{tab:site}
\begingroup\small\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llccc@{}}
\toprule
Operation & $S$ & $\BWT(S)$ & $\BWT(S\$)$ & $(\rc(S),\rs(S))$\\
\midrule
Original & $U\underline{\zero}\one$ & $\bits{1}^{11}\,\bits{0}^{2}\,\bits{1}\,\bits{0}^{2}\,\bits{1}\,\bits{0}^{16}$ & $\bits{1}^{13}\,\$\,\bits{0}^{20}$ & $(6,3)$\\
Insertion & $U\underline{\one}\zero\one$ & $\bits{1}^{11}\,\bits{0}^{2}\,\bits{1}\,\bits{0}^{2}\,\bits{1}\,\bits{0}^{15}\,\bits{1}\,\bits{0}$ & $\bits{1}^{11}\,\$\,\bits{1}\,\bits{0}^{2}\,\bits{1}\,\bits{0}^{13}\,\bits{1}\,\bits{0}^{5}$ & $(8,8)$\\
Deletion & $U\one$ & $\bits{1}^{11}\,\bits{0}^{2}\,\bits{1}\,\bits{0}^{14}\,\bits{1}\,\bits{0}^{3}$ & $\bits{1}^{10}\,\$\,\bits{1}\,\bits{0}^{2}\,\bits{1}\,\bits{0}^{5}\,\bits{1}\,\bits{0}^{12}$ & $(6,8)$\\
Substitution & $U\underline{\one}\one$ & $\bits{1}^{11}\,\bits{0}^{2}\,\bits{1}\,\bits{0}^{14}\,\bits{1}\,\bits{0}^{2}\,\bits{1}\,\bits{0}$ & $\bits{1}^{10}\,\$\,\bits{1}\,\bits{0}^{2}\,\bits{1}\,\bits{0}^{5}\,\bits{1}\,\bits{0}^{11}\,\bits{1}\,\bits{0}$ & $(8,10)$\\
\bottomrule
\end{tabular*}
\endgroup
\end{table}

Since the cyclic BWT is invariant under rotation, we can rotate
$UaV$ to $VUa$ and perform the three operations at the last
position. The resulting strings are $VUba$, $VU$, and $VUb$,
respectively. With an endmarker we cannot choose the starting
position in this way. Our construction still permits the edit at
one of the last three positions of $T$.

\paragraph{Consequences of Theorem~\ref{thm:main}.}
For $r=\omega(1)$, we have $\log n/\log r=o(\log n)$.
On the other hand, for $r=\Theta(\log^2 n)$ the maximum ratio
is $\Theta(\log n/\log\log n)$. Hence a single edit can increase
$r$ by $\omega(r)$ runs. In particular, there are no absolute
constants $C,C'$ such that $r(T')\le Cr+C'\log n$ for all $T,T'$.
For $r=n^{\Theta(1)}$ the multiplicative sensitivity is $\Theta(1)$.

Theorem~\ref{thm:main} also implies $r(T')-r=O(r\log n/\log r)$
for $r\ge2$. This improves the $O(r\log r\log n)$ upper bound of
Akagi et al.~\cite{AFI} by a factor of $(\log r)^2$ and settles
the question of its tightness for $r=\omega(1)$ raised
in~\cite[Section~6]{GILRSU}.
\subsection{Additive sensitivity}\label{sec:as}
For each operation $\circ$, we define the additive sensitivity by
\[
 \mathrm{AS}_\circ(n,r)=
 \max_{\substack{T\in\Sigma^n,\ r(T)=r\\ T'\in\mathcal E_\circ(T)}}
    \{r(T')-r(T)\}=r\bigl(\mathrm{MS}_\circ(n,r)-1\bigr).
\]
If $\mathrm{MS}_\circ(n,r)=\Theta(1)$, Theorem~\ref{thm:main} alone does
not tell us how large the difference $r(T')-r(T)$ can be.
For example, if $r$ is close to $n$, there are few pairs of
equal adjacent characters in the BWT of $T$. Each run of length
$k$ contributes $k-1$ such pairs. Thus there are $n-r$ such pairs without
the endmarker and $n+1-r$ with it.
Our second result shows how this quantity affects the additive
sensitivity.
\Needspace{7\baselineskip}
\begin{theorem}[Additive sensitivity]\label{thm:add}
Let $|\Sigma|\ge17$. For any sufficiently large $n$, any
feasible $r\le n-2$, and any $\circ\in\{\mathrm{ins},\mathrm{del},\mathrm{sub}\}$, we have
\begin{equation}\label{eq:additive}
 \mathrm{AS}_\circ(n,r)=
 \Theta\!\left(\min\!\left\{\frac{r\log n}{\log r},\
              \sqrt{n-r}+\log n,\ n-r\right\}\right).
\end{equation}
\end{theorem}

The upper bound holds for any alphabet. If $n-r\ge14\sqrt{r\log r}$,
the lower bound also holds for any alphabet of size at least two
(Appendix~\ref{sec:binadd}).
The first term in~\eqref{eq:additive} follows from Theorem~\ref{thm:main}.
The last counts equal adjacent pairs, up to the change in length.
The second term bounds the net decrease in the number of such pairs.
It refines Kociumaka's preliminary $O(\sqrt n)$ upper bound~\cite{Koc}
by taking both $n$ and $r$ into account. In particular,
$\sqrt{n-r}+\log n=o(\sqrt n)$ when $n-r=o(n)$.

For example, suppose that $|\Sigma|\ge17$. For $r=\Theta(n^{1/3})$,
$r\sim n/2$, and $n-r=\Theta(\sqrt{\log n})$, the multiplicative
sensitivity is $\Theta(1)$ in all three cases. The additive sensitivity,
on the other hand, is $\Theta(n^{1/3})$, $\Theta(\sqrt n)$, and
$\Theta(\sqrt{\log n})$, respectively. Each of the three terms
in~\eqref{eq:additive} is the smallest in one of these cases.
When $n-r=\Theta(\log n)$, the increase can still be $\Theta(\log n)$.
Thus the $\log n$ term in $\sqrt{n-r}+\log n$ is necessary.

\paragraph{Exact values for large $r$.}
Let $\eta=0$ for $\rc$ and $\eta=1$ for $\rs$.
Then $d=n+\eta-r$ is the number of equal adjacent pairs. For $|\Sigma|\ge17$, sufficiently
large $n$, and $6\cdot 2^d-1\le n$, there exists a
string $T$ for which each operation eliminates all $d$ pairs of
equal adjacent characters. Every run in the resulting BWT has length
one. Since the lengths of the three BWTs are $n+\eta+1$,
$n+\eta-1$, and $n+\eta$, respectively, we obtain the following
exact values, including the cases where $r>n-2$.
\[
 \mathrm{AS}_{\mathrm{ins}}(n,r)=d+1,\qquad
 \mathrm{AS}_{\mathrm{del}}(n,r)=d-1,\qquad
 \mathrm{AS}_{\mathrm{sub}}(n,r)=d.
\]
In particular, if $d=0$, deletion necessarily decreases the number
of runs by at least one. For the above exact values and the lower
bound of Theorem~\ref{thm:add}, we can again choose the same $UaV$
with $|V|\le2$ and the same $b\ne a$ for all three operations.

For unary strings, the additive sensitivity is zero for deletion
and $\Theta(1)$ for insertion and substitution.

\paragraph{Comparison with the initial number of runs.}
For any sequence of feasible pairs $(n,r)$ with $n\to\infty$,
the following equivalences hold for each operation and either BWT
convention, even over a binary alphabet.
\[
 \begin{aligned}
  \mathrm{AS}_\circ(n,r)=\omega(r)&\quad\Longleftrightarrow\quad r=n^{o(1)},\\
  \mathrm{AS}_\circ(n,r)=o(r)&\quad\Longleftrightarrow\quad r=\omega(\sqrt n).
 \end{aligned}
\]
We prove both equivalences at the end of Section~\ref{sec:combine}.

\subsection{Outline of the proofs}
Figure~\ref{fig:plan} summarizes the proofs of
Theorems~\ref{thm:main} and~\ref{thm:add}. The proofs of the upper
bounds in Sections~\ref{sec:upper} and~\ref{sec:slack} can be read
independently of the lower bound constructions.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 box/.style={stateB,align=center,minimum width=42mm,minimum height=10.8mm,
 font=\small\sffamily,inner sep=2pt},
 result/.style={box,fill=lightB,draw=accentB,line width=.9pt},
 lab/.style={tagB,font=\footnotesize\sffamily}]
 \node[box] (rot) at (0,0) {Sections \ref{sec:records}--\ref{sec:many}\\Alternating labels};
 \node[box] (enc) at (5.45,0) {Appendix \ref{sec:binary}\\Fitting $n$ and $r$};
 \node[result] (mul) at (10.9,0) {Theorem \ref{thm:main}\\Multiplicative sensitivity};
 \node[box] (gap) at (0,-1.94) {Section \ref{sec:upper}\\Counting by prefix length};
 \node[box] (dis) at (0,-3.94) {Section \ref{sec:slack}\\Inversions and equal pairs};
 \node[result] (add) at (5.45,-3.94) {Theorem \ref{thm:add}\\Additive sensitivity};
 \node[box] (high) at (10.9,-3.94) {Section \ref{sec:match}, Appendix \ref{sec:coding}\\Removing equal pairs};
 \draw[arrowB] (rot) -- (enc);
 \draw[arrowB] (enc) -- (mul);
 \draw[arrowB] (gap.north east) -- (enc.south west);
 \draw[arrowB] (gap.east) -- node[lab,pos=.45]{upper bound} (9.5,-1.94) -- (9.5,-.55);
 \draw[arrowB] (gap.south east) -- (add.north west);
 \draw[arrowB] (dis) -- (add);
 \draw[arrowB] (mul.south) -- node[lab,align=center]{lower bound for\\small $r$} (high.north);
 \draw[arrowB] (high) -- (add);
\end{tikzpicture}
\caption{Arrows indicate where each result is used. Applying the upper bound of Section~\ref{sec:upper}
to the inverse edit gives a lower bound for large $r$. Appendix~\ref{sec:binadd}
gives the additive lower bound over a binary alphabet for $n-r\ge14\sqrt{r\log r}$.}\label{fig:plan}
\end{figure}

\paragraph{Upper bounds.}
We compare rotations before and after the edit by reading them
cyclically. The label of a rotation is its last character.
A new rotation with label $b$ separates two $a$'s in a run if it lies
between two consecutive old rotations with label $a\ne b$.
In Section~\ref{sec:upper} we show that extending such a rotation
one character to the left places it in one of only $r+1$ gaps
among the old rotations. We group the new rows according to the length of
their longest prefix shared with an old row. For $r\ge2$ there are
$O(\log n/\log r)$ ranges of lengths. Comparing two consecutive prefix
lengths and summing the differences bounds the contribution of each
range by $O(r)$ runs.

In Section~\ref{sec:slack} we consider pairs of rotations with
distinct labels whose relative order changes after the edit.
We bound the number of rows we need to remove to eliminate these
inversions in terms of the number of equal adjacent pairs in the
original BWT. Both upper bounds use Lemma~\ref{lem:window}, which
locates the first mismatches of several occurrences of a substring.

\paragraph{Lower bounds.}
Moving several occurrences of a character across a run boundary
may create only one new run of this character. We therefore
construct a string in which two characters alternate near each of
$\Theta(r)$ run boundaries after the edit. In
Sections~\ref{sec:records} and~\ref{sec:many} we use the last-to-first
(LF) mapping to obtain $\Theta(\log n/\log r)$ alternations per
boundary. In Appendix~\ref{sec:binary} we encode this string over
a binary alphabet to obtain a string of length $n$ with exactly $r$ BWT runs. For small $r$, we use a single run boundary
(Appendix~\ref{sec:small}). Finally, for the additive lower bound
in the case where the ratio is bounded, we construct strings for
which one edit removes many equal adjacent pairs
(Section~\ref{sec:match} and Appendices~\ref{sec:coding}
and~\ref{sec:binadd}).

\section{Upper bound on the multiplicative sensitivity}\label{sec:upper}
In this section, we show that a single-character edit increases
$r$ by a factor of at most $O(\log n/\log r)$ for $r\ge2$.
Let $X=T$ and $Y=T'$ for the cyclic BWT, and let $X=T\$$ and
$Y=T'\$$ for the BWT with an endmarker. Let $m=|X|$ and $m'=|Y|$.
We assume $n\ge2$. For any nonempty string $S$, let $S[i]$ denote the $i$th
character of $S$, and let $S[i..j]$ denote the substring of $S$
beginning at position $i$ and ending at position $j$. Positions
begin at $1$, and $S[i..j]=\varepsilon$ if $i>j$. When reading
$S$ cyclically, we take positions modulo $|S|$.

For each position $i$ of $S$, we call the infinite periodic string
obtained by reading $S$ cyclically from $i$ a \emph{row} of $S$.
Its \emph{label} is $S[i-1]$. Sorting these rows gives the same order
as sorting the rotations of $S$. Thus the sequence of their labels
is $\BWT(S)$. We refer to the rows of $X$ and $Y$ as the old and
new rows, respectively.

We use infinite rows since $X$ and $Y$ may have different lengths.
For $X=\bits{01}$ and $Y=\bits{001}$, the finite
rotations satisfy $\bits{01}<\bits{010}$, whereas
$(\bits{01})^\omega>(\bits{010})^\omega$ at the fourth character.
With infinite rows, a left extension simply prepends one character.

Equal rows have equal labels. We retain all copies of equal rows and
preserve their order when passing to a sublist. In the merged order
of the old and new rows, new rows precede old rows in case of ties.

\subsection{Backward extension}
Let $L=\BWT(X)$ and $r=\runs(L)$. We number the $m+1$ gaps
among the sorted old rows from $0$ to $m$, including both ends.
For each position $i$ of $Y$, let $p_i$ be the gap containing the
new row starting at $i$, namely, the number of old rows
lexicographically smaller than this row. Let $c_i=Y[i-1]$ be its
label. For each character $c$, let $C_c$ denote the number of
characters in $L$ smaller than $c$, and let $\occ_c(p)$ denote
the number of occurrences of $c$ in $L[1..p]$. Then we have
\begin{equation}\label{eq:back}
                 p_{i-1}=C_{c_i}+\occ_{c_i}(p_i).
\end{equation}
Indeed, exactly $C_{c_i}$ old rows start with a character smaller
than $c_i$. Of those starting with $c_i$, exactly $\occ_{c_i}(p_i)$
have a suffix following $c_i$ smaller than the new row at $i$.
The same argument applies when we prepend a character to any
infinite string, even if the string coincides with an old row,
since only strictly smaller rows contribute to the gap.

We partition the sequence of new labels in each gap into runs.
We call a run in gap $p$ \emph{ordinary} if $p>0$ and its label is
$L[p]$. Inserting only the ordinary runs into the old BWT repeats
characters already present. Each of the other runs adds at most two
runs, and deleting the old characters cannot increase the number of
runs. Hence, if $Q$ is the total number of nonordinary runs in the gaps,
\begin{equation}\label{eq:merge}
                           r(T')\le r+2Q.
\end{equation}

The following lemma shows why it is useful to distinguish the two types of runs.
Recall that the LF permutation sends old rank $j$ to
$\LF(j)=C_{L[j]}+\occ_{L[j]}(j)$.
\begin{lemma}\label{lem:unmarked}
Let $S$ consist of 0 and the values $\LF(j)$ for the $r$ run ends
$j$ of $L$. If the row at $i$ belongs to a nonordinary run, then
$p_{i-1}\in S$.
\end{lemma}
\begin{proof}
If $c_i$ occurs in $L[1..p_i]$, its last occurrence $j$ in this
substring ends a run of $L$, since $L[p_i]\ne c_i$.
By~\eqref{eq:back}, $p_{i-1}=\LF(j)$. Otherwise, $p_{i-1}=C_{c_i}$.
If this value is positive, let $a$ be the largest character in $L$
smaller than $c_i$. Then $C_{c_i}$ is the LF value of the last occurrence
of $a$ in $L$.
\end{proof}

Thus extending a new row in a nonordinary run to the left places it
in one of only $r+1$ gaps. Equivalently, if the extended row lies outside
these gaps, the original row belongs to an ordinary run. We will use
this observation to bound $Q$.

\paragraph{Two rows in the same gap.}
Consider starts 22 and 27 of the edited string in Figure~\ref{fig:rows}
on the next page. Both rows begin with $\bits{0100}$ and lie in gap
16. They have different labels, so extending them to the left
separates them. Here $L[16]=\zero$ and $S=\{0,1,21,34\}$.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
  \node[smallB] at (2.5,.68) {Prefix of length 4};
  \node[smallB] at (10,.68) {Prefix of length 5};
  \foreach \y/\i/\j/\c/\p/\col in {0/22/21/0/3/accentB,-1/27/26/1/34/rustB}{
    \node[stateB,draw=\col,fill=\col!5,minimum width=47mm,font=\small] at (2.5,\y)
      {Start $\i$ \quad $\bits{0100}$ \quad Gap 16};
    \draw[arrowB,draw=\col] (4.95,\y)--node[above,smallB,text=\col]{prepend $\mathtt{\c}$}(7.44,\y);
    \node[stateB,draw=\col,fill=\col!5,minimum width=49mm,font=\small] at (10,\y)
      {Start $\j$ \quad $\mathtt{\c 0100}$ \quad Gap $\p$};
  }
\end{tikzpicture}
\end{center}
The row at 22 belongs to an ordinary run and reaches gap $3\notin S$.
The row at 27 belongs to a nonordinary run and reaches gap $34\in S$.
More generally, all rows in one gap with the same prefix and label
acquire the same longer prefix and gap. This is the basis of the
comparison in Section~\ref{sec:sum}.

\clearpage
\paragraph{A running example.}
Consider the substitution in Table~\ref{tab:site}. We change $T[32]=\zero$ to
$\one$, so $X=U\zero\one\$$ and $Y=U\one\one\$$. The number of BWT runs
increases from 3 to 10. In Figure~\ref{fig:rows}, the row starting at position 27
moves from rank 12 to rank 15. Exactly 16 old rows precede this new row,
so its gap is $p_{27}=16$.

\begin{center}
\begin{minipage}{\linewidth}
\captionsetup{type=figure}
\centering
\begin{tikzpicture}[x=1mm,y=-4.51mm]
\newcommand{\edited}[1]{\textcolor{rustB}{\underline{\textbf{#1}}}}
\newcommand{\suffixrow}[4]{%
  \node[anchor=east,inner sep=0pt,text=inkB,font=\footnotesize] at (6,#1) {#1};
  \node[anchor=east,inner sep=0pt,text=inkB,font=\footnotesize] at (12.6,#1) {#2};
  \node[inner sep=0pt,font=\ttfamily\bfseries\small] at (18.5,#1) {\strut #3};
  \node[anchor=west,inner sep=0pt,font=\ttfamily\fontsize{8}{9}\selectfont] at (23.1,#1) {\strut #4};}
\newcommand{\gapdata}[3]{%
  \node[inner sep=0pt,font=\footnotesize] at (76.5,#1) {#2};
  \node[inner sep=0pt,font=\footnotesize] at (82.4,#1) {#3};}
\newcommand{\suffixhead}[4]{%
  \node[font=\small\bfseries] at (#1/2,-2.13) {#2\quad #3\quad #4};
  \draw[inkB,line width=.65pt] (0,-1.39)--(#1,-1.39);
  \node[font=\scriptsize,inner sep=0pt] at (3.25,-.43) {Rank};
  \node[font=\footnotesize,inner sep=0pt] at (10.9,-.43) {$i$};
  \node[font=\scriptsize\bfseries,inner sep=0pt] at (18.5,-.43) {BWT};
  \node[anchor=west,inner sep=0pt,font=\footnotesize] at (23.5,-.43) {Suffix starting at $i$};
  \draw[inkB!65,thin] (0,.43)--(#1,.43);
  \draw[inkB,line width=.65pt] (0,34.57)--(#1,34.57);}
\newcommand{\runband}[3]{\fill[#3] (15.2,#1-.5) rectangle (21.8,#2+.5);}
\newcommand{\runbreak}[1]{\draw[black!80,line width=.5pt] (15.2,#1-.5)--(21.8,#1-.5);}
\newcommand{\focusrow}[2]{\draw[accentB,line width=.85pt,rounded corners=.4mm] (7.4,#1-.47) rectangle (#2,#1+.47);}
\begin{scope}
\suffixhead{73.6}{(a) Before substitution}{$X=T\$$}{3 runs}
\runband{1}{13}{lightB}
\runband{14}{14}{coolB}
\runbreak{14}
\runband{15}{34}{paleB}
\runbreak{15}
\focusrow{12}{35.8}
\suffixrow{1}{34}{1}{\$}
\suffixrow{2}{21}{1}{00100101001\edited{0}1\$}
\suffixrow{3}{8}{1}{001001010010100100101001\edited{0}1\$}
\suffixrow{4}{29}{1}{001\edited{0}1\$}
\suffixrow{5}{16}{1}{0010100100101001\edited{0}1\$}
\suffixrow{6}{3}{1}{00101001001010010100100101001\edited{0}1\$}
\suffixrow{7}{24}{1}{00101001\edited{0}1\$}
\suffixrow{8}{11}{1}{001010010100100101001\edited{0}1\$}
\suffixrow{9}{32}{1}{\edited{0}1\$}
\suffixrow{10}{19}{1}{0100100101001\edited{0}1\$}
\suffixrow{11}{6}{1}{01001001010010100100101001\edited{0}1\$}
\suffixrow{12}{27}{1}{01001\edited{0}1\$}
\suffixrow{13}{14}{1}{010010100100101001\edited{0}1\$}
\suffixrow{14}{1}{\$}{0100101001001010010100100101001\edited{0}1\$}
\suffixrow{15}{22}{0}{0100101001\edited{0}1\$}
\suffixrow{16}{9}{0}{01001010010100100101001\edited{0}1\$}
\suffixrow{17}{30}{0}{01\edited{0}1\$}
\suffixrow{18}{17}{0}{010100100101001\edited{0}1\$}
\suffixrow{19}{4}{0}{0101001001010010100100101001\edited{0}1\$}
\suffixrow{20}{25}{0}{0101001\edited{0}1\$}
\suffixrow{21}{12}{0}{01010010100100101001\edited{0}1\$}
\suffixrow{22}{33}{0}{1\$}
\suffixrow{23}{20}{0}{100100101001\edited{0}1\$}
\suffixrow{24}{7}{0}{1001001010010100100101001\edited{0}1\$}
\suffixrow{25}{28}{0}{1001\edited{0}1\$}
\suffixrow{26}{15}{0}{10010100100101001\edited{0}1\$}
\suffixrow{27}{2}{0}{100101001001010010100100101001\edited{0}1\$}
\suffixrow{28}{23}{0}{100101001\edited{0}1\$}
\suffixrow{29}{10}{0}{1001010010100100101001\edited{0}1\$}
\suffixrow{30}{31}{0}{1\edited{0}1\$}
\suffixrow{31}{18}{0}{10100100101001\edited{0}1\$}
\suffixrow{32}{5}{0}{101001001010010100100101001\edited{0}1\$}
\suffixrow{33}{26}{0}{101001\edited{0}1\$}
\suffixrow{34}{13}{0}{1010010100100101001\edited{0}1\$}
\end{scope}
\begin{scope}[xshift=74.6mm]
\suffixhead{84.9}{(b) After substitution}{$Y=T'\$$}{10 runs}
\node[font=\footnotesize,inner sep=0pt] at (76.5,-.43) {$p_i$};
\node[font=\footnotesize,inner sep=0pt] at (82.4,-.43) {$s_i$};
\runband{1}{10}{lightB}
\runband{11}{11}{coolB}
\runbreak{11}
\runband{12}{12}{lightB}
\runbreak{12}
\runband{13}{14}{paleB}
\runbreak{13}
\runband{15}{15}{lightB}
\runbreak{15}
\runband{16}{20}{paleB}
\runbreak{16}
\runband{21}{21}{lightB}
\runbreak{21}
\runband{22}{32}{paleB}
\runbreak{22}
\runband{33}{33}{lightB}
\runbreak{33}
\runband{34}{34}{paleB}
\runbreak{34}
\focusrow{15}{35.8}
\suffixrow{1}{34}{1}{\$}\gapdata{1}{1}{32}
\suffixrow{2}{8}{1}{001001010010100100101001\edited{1}1\$}\gapdata{2}{3}{24}
\suffixrow{3}{21}{1}{00100101001\edited{1}1\$}\gapdata{3}{3}{11}
\suffixrow{4}{3}{1}{00101001001010010100100101001\edited{1}1\$}\gapdata{4}{6}{29}
\suffixrow{5}{16}{1}{0010100100101001\edited{1}1\$}\gapdata{5}{6}{16}
\suffixrow{6}{11}{1}{001010010100100101001\edited{1}1\$}\gapdata{6}{8}{21}
\suffixrow{7}{24}{1}{00101001\edited{1}1\$}\gapdata{7}{8}{8}
\suffixrow{8}{29}{1}{001\edited{1}1\$}\gapdata{8}{8}{3}
\suffixrow{9}{6}{1}{01001001010010100100101001\edited{1}1\$}\gapdata{9}{11}{26}
\suffixrow{10}{19}{1}{0100100101001\edited{1}1\$}\gapdata{10}{11}{13}
\suffixrow{11}{1}{\$}{0100101001001010010100100101001\edited{1}1\$}\gapdata{11}{14}{31}
\suffixrow{12}{14}{1}{010010100100101001\edited{1}1\$}\gapdata{12}{14}{18}
\suffixrow{13}{9}{0}{01001010010100100101001\edited{1}1\$}\gapdata{13}{16}{23}
\suffixrow{14}{22}{0}{0100101001\edited{1}1\$}\gapdata{14}{16}{10}
\suffixrow{15}{27}{1}{01001\edited{1}1\$}\gapdata{15}{16}{5}
\suffixrow{16}{4}{0}{0101001001010010100100101001\edited{1}1\$}\gapdata{16}{19}{28}
\suffixrow{17}{17}{0}{010100100101001\edited{1}1\$}\gapdata{17}{19}{15}
\suffixrow{18}{12}{0}{01010010100100101001\edited{1}1\$}\gapdata{18}{21}{20}
\suffixrow{19}{25}{0}{0101001\edited{1}1\$}\gapdata{19}{21}{7}
\suffixrow{20}{30}{0}{01\edited{1}1\$}\gapdata{20}{21}{2}
\suffixrow{21}{33}{1}{1\$}\gapdata{21}{22}{33}
\suffixrow{22}{7}{0}{1001001010010100100101001\edited{1}1\$}\gapdata{22}{24}{25}
\suffixrow{23}{20}{0}{100100101001\edited{1}1\$}\gapdata{23}{24}{12}
\suffixrow{24}{2}{0}{100101001001010010100100101001\edited{1}1\$}\gapdata{24}{27}{30}
\suffixrow{25}{15}{0}{10010100100101001\edited{1}1\$}\gapdata{25}{27}{17}
\suffixrow{26}{10}{0}{1001010010100100101001\edited{1}1\$}\gapdata{26}{29}{22}
\suffixrow{27}{23}{0}{100101001\edited{1}1\$}\gapdata{27}{29}{9}
\suffixrow{28}{28}{0}{1001\edited{1}1\$}\gapdata{28}{29}{4}
\suffixrow{29}{5}{0}{101001001010010100100101001\edited{1}1\$}\gapdata{29}{32}{27}
\suffixrow{30}{18}{0}{10100100101001\edited{1}1\$}\gapdata{30}{32}{14}
\suffixrow{31}{13}{0}{1010010100100101001\edited{1}1\$}\gapdata{31}{34}{19}
\suffixrow{32}{26}{0}{101001\edited{1}1\$}\gapdata{32}{34}{6}
\suffixrow{33}{32}{1}{\edited{1}1\$}\gapdata{33}{34}{1}
\suffixrow{34}{31}{0}{1\edited{1}1\$}\gapdata{34}{34}{1}
\end{scope}
\end{tikzpicture}
\caption{Read each BWT from top to bottom. The entry next to each suffix
is its preceding character. Horizontal lines separate runs, and the
underlined bit is at position 32. Within each string, suffixes and rotations
have the same order. To compare an old row with a new row we read cyclically,
even past $\$$. The last two columns show the gap $p_i$ and the length $s_i$
of the longest prefix shared with an old row.}\label{fig:rows}
\end{minipage}
\end{center}

The boxed row in (b) begins with $\bits{0100111}\$$. It lies between the
old rows of ranks 16 and 17, which begin with $\bits{010010}$ and
$\bits{0101}$, respectively. Both have label $\zero$, whereas $c_{27}=\one$.
Thus the row at 27 belongs to a nonordinary run in gap 16.
The corresponding bit in the BWT of $Y$ is the isolated $\one$ at rank 15.
\clearpage

In Figure~\ref{fig:rows}(a), $L=\one^{13}\$\zero^{20}$. The LF values
in order are $22,\ldots,34,1,\ldots,21$, so $S=\{0,1,21,34\}$.
For the boxed row, $C_{\one}=21$ and $\occ_{\one}(16)=13$. Hence
$p_{26}=34\in S$, as in Lemma~\ref{lem:unmarked}. The new labels
in gaps 16 and 34 are $\bits{001}$ and $\bits{0010}$, respectively.
In each gap the only nonordinary run is the single $\one$.
The two other nonordinary runs are in gaps 14 and 22, so
$Q=4$ and~\eqref{eq:merge} gives $10\le3+2\cdot4$.

\subsection{Rows with a long common prefix}

Suppose we sort the rows starting in a short interval of text positions.
We need to bound the number of times two consecutive rows agree for a
long prefix but have different labels. Reading the text backward turns
the two labels into the first mismatch. Many pairs may have a common
endpoint. The next lemma shows when three positions suffice to meet
all the pairs. We also use it in Section~\ref{sec:slack}.

\begin{lemma}\label{lem:window}
Let $V$ be a string indexed from $0$, and let $\ell_s$ be the length of
the longest common prefix of $V$ and $V[s..|V|)$, where the right endpoint
is excluded. Let $h\ge1$. Consider any collection of positive offsets $s$
such that $\ell_s\ge h$, $s+\ell_s<|V|$, and the largest and smallest
offsets differ by at most $h$. We can choose at most three positions
of $V$ such that each pair $\{\ell_s,s+\ell_s\}$ contains at least
one of these positions.
\end{lemma}
\begin{proof}
The claim is immediate for at most one offset. Otherwise, let $a<b$
be the extreme offsets and let $p=b-a$. The length-$h$ occurrences
at $a,b$ overlap or touch, since $p\le h$.

We compare each character with the one $p$ positions earlier. Let
$P$ be the first position of a mismatch at or after $p$, and $Q$ the
first such position at or after $b$. In either case we use $|V|$ if
there is no mismatch. Since $V[a..a+h)=V[b..b+h)$, we have $Q\ge b+h$.
Thus, for every offset $s$ under consideration, $P\ge p$ and $Q-s\ge p$.
We claim that
\begin{equation}\label{eq:stops}
            \ell_s=\min\{P,Q-s\}\qquad\text{if }P\ne Q-s.
\end{equation}
Indeed, the copies at $0,s$ agree for their first $p$ characters.
Until either comparison stops, both copies repeat the character
$p$ positions earlier, since $s+p\ge b$. If one comparison stops
first, only that copy departs from the repetition or reaches the end.

Thus either $\ell_s=P$ or $s+\ell_s=Q$, except possibly for the
single offset $s=Q-P$. For this offset choose either endpoint.
We retain only positions occurring in the pairs.
\end{proof}
\paragraph{The necessity of three positions.}\label{par:three}
Let $V=\bits{0000010000001100}$, $h=4$, and $s\in\{6,7,8\}$.
Here $p=2$, $P=5$, and $Q=12$. For $s=7$, both copies depart
from the repetition at the same time. The two characters at
positions 5 and 12 are both $\one$, so the match continues for
one more character.
\[
\begin{array}{@{}crrccc@{}}
\toprule
s&P&Q-s&\ell_s&\{\ell_s,s+\ell_s\}&\text{Chosen position}\\ \midrule
6&5&6&5&\{5,11\}&5\\
7&5&5&6&\{6,13\}&6\\
8&5&4&4&\{4,12\}&12\\ \bottomrule
\end{array}
\]
The pairs are disjoint. Hence two positions do not suffice.

We next divide the text into short blocks. For any two blocks,
Lemma~\ref{lem:window} will bound the number of relevant adjacent
pairs with one start in each block by six.
\begin{lemma}\label{lem:local}
Let $W$ be a cyclic interval of $w$ positions of $Y$, possibly the
entire string. In the sorted list of rows starting in $W$, let $J_\ell$
be the number of adjacent pairs with distinct labels and a common
prefix of length at least $\ell\ge1$. Then
$J_\ell=O((1+w/\ell)^2)$.
\end{lemma}
\begin{proof}
Unroll $W$ in the periodic extension of $Y$. Let $g=\lceil\ell/3\rceil$
and partition $W$ in text order into $K=\lceil w/g\rceil$ blocks of
at most $g$ positions. Fix two blocks, possibly equal. For a pair
contributing to $J_\ell$ with starts $i<j$ in these blocks, let $b$
be the beginning of the block containing $j$. All length-$\ell$
substrings starting in this block contain position $c=b+\ell-1$.
We can therefore read backward from the same position $c$ for every
such pair.

Read the text backward from $c$ to obtain $V$, continuing through
the character preceding the first position of $W$. For $s=j-i$,
\[
                    \ell_s=c-j+1,\qquad s+\ell_s=c-i+1 .
\]
Indeed, the rows agree for at least $c-j+1$ characters, and the labels
$Y[j-1]$ and $Y[i-1]$ differ. For instance, in Figure~\ref{fig:rows}(b)
take $W=[21,32]$, $\ell=4$, and $(i,j)=(22,27)$. Then $g=2$,
$b=27$, and $c=30$. The labels at positions 21 and 26 give the
mismatch at positions $9$ and $4$ of $V$, respectively.

Our choice of $g$ ensures that the offsets vary by at most
$2(g-1)\le\ell-g+1$, while $\ell_s\ge\ell-g+1$. Hence
Lemma~\ref{lem:window} with $h=\ell-g+1$ gives at most three
positions meeting all the pairs in $V$. The map $z\mapsto c+1-z$
takes these positions back to starts in $W$. Each start has at most
two neighbors in the sorted list. Thus $J_\ell\le6\binom{K+1}{2}$.
\end{proof}

\subsection{Summing over prefix lengths}\label{sec:sum}

We estimate $Q$ by considering ranges of common prefix lengths. For each start $i$ of $Y$, let $s_i$ be the length
of the longest prefix shared with an old row, possibly infinite.
Fix integers $D\ge1$ and $B\ge2$. In each gap consider the full
sequence of new labels. Let $Q_D$ be the total number of nonordinary
runs that contain at least one row starting at a position $i$ with
\[
                         D\le s_i<BD .
\]
For $D\ge m'$ we omit the upper cutoff. A run can contribute to
more than one range.

For example, take $D=4$ and $B=3$ in Figure~\ref{fig:rows}(b).
In gap 16 the single $\one$ at start 27 contributes to $Q_D$ since
$s_{27}=5$. In gap 34 the labels are $\bits{0010}$. The row at 26
satisfies $s_{26}=6$, but belongs to an ordinary run of zeros.
The nonordinary $\one$ is at start 32 with $s_{32}=1$. Thus gap 34
contributes nothing. In fact $Q_D=1$.

Mark the inserted or substituted character of $Y$, or the character
following a deletion, reading cyclically. A substring avoiding the
mark occurs in $X$. Thus a row with $s_i<BD$ must reach the mark
within its first $BD$ characters. All starts in our range lie in
the window $W$ of $BD$ positions ending at the mark, or in the
entire circle if $BD\ge m'$. At most one start has $s_i=0$.

\paragraph{Groups at two consecutive lengths.}
For a prefix length $\ell$, consider the starts $i$ in $W$ with
$s_i\ge\ell$. Group them by gap and length-$\ell$ prefix. Let $q_\ell$
be the number of nonempty groups. Each group is an interval in the
sorted list for $W$. Each gap contains at most two groups, since a
prefix shared with an old row must occur at one of the old rows
immediately adjacent to the gap.

Let $T_\ell$ be the total number of runs of labels when we consider
each group separately. The first row of each group begins a run
within that group. Each further run begins at one of the $J_\ell$
changes of label in Lemma~\ref{lem:local}. Hence
$T_\ell\le q_\ell+J_\ell$. To bound the number of \emph{nonordinary}
runs, we will subtract a lower bound on the number of \emph{ordinary}
runs. We obtain this lower bound from the groups at length $\ell+1$.

\paragraph{From a group to an ordinary run.}
In our example $W=[21,32]$. Consider the group at length 5
in gap $16\notin S$.
Removing the first character takes us to a group at length 4.
\[
\begin{array}{@{}lcccc@{}}
\toprule
\text{Prefix length}&\text{Starts}&\text{Gap}&\text{Prefix}&\text{Labels}\\ \midrule
5&22,27&16&\bits{01001}&\zero,\one\\
4&23,28&29&\bits{1001}&\zero,\zero\\ \bottomrule
\end{array}
\]
Since $L[29]=\zero$, either choice in the first group gives the
same ordinary run in the second group, as predicted by
Lemma~\ref{lem:unmarked}. Conversely, from this run we recover the
first group. Prepending its label $\zero$ gives the prefix
$\bits{01001}$, and~\eqref{eq:back} gives the gap
$C_{\zero}+\occ_{\zero}(29)=1+(29-14)=16$. Thus two different
groups cannot give this same run.

In general, this argument applies to all but $O(r)$ groups at
length $\ell+1$. The resulting difference $q_\ell-q_{\ell+1}$
will cancel at intermediate lengths when we sum the bounds.

\begin{lemma}\label{lem:band}
For $\lceil D/2\rceil\le\ell\le D$ we have
\begin{equation}\label{eq:tel}
            Q_D\le q_\ell-q_{\ell+1}+J_\ell+2(r+1)+1 .
\end{equation}
Consequently $Q_D=O(r+B^2)$.
\end{lemma}
\begin{proof}
We have shown that $T_\ell\le q_\ell+J_\ell$. To obtain a lower bound
on $T_\ell$, we consider nonordinary and ordinary runs separately.
\[
  \underbrace{Q_D}_{\text{lower bound for nonordinary runs}}+
  \underbrace{q_{\ell+1}-2(r+1)-1}_{\text{lower bound for ordinary runs}}
      \ \le\ T_\ell\ \le\ q_\ell+J_\ell .
\]

\emph{Nonordinary runs.}
Choose one start in the range from each run contributing to $Q_D$.
Since $\ell\le D$, each chosen start occurs in a group at length
$\ell$. We show that any two chosen starts in the same group
belong to distinct runs within that group.
Every row between the two chosen rows in their gap has the same
length-$\ell$ prefix. If one of these intervening rows shared $BD$
characters with an old row, then so would every row between it and
that old row, including one of the two chosen rows. This contradicts
the upper cutoff. Thus all intervening starts lie in $W$ and remain
in the group. When we omit the cutoff, $W$ is the entire circle.
Hence at least one change of label remains between the two chosen rows.

\emph{Ordinary runs.}
Of the $q_{\ell+1}$ groups, at most $2(r+1)$ have a gap in $S$.
From each remaining group choose a start $i$ with $i+1\in W$ if
possible. At most one group is lost, since only the last position
of a proper window can have its successor outside $W$.
Removing the common first character of row $i$ and its matching old
row gives $s_{i+1}\ge\ell$. Since $p_i\notin S$, the row at $i+1$
belongs to an ordinary run by Lemma~\ref{lem:unmarked}.

Two different groups at length $\ell+1$ cannot give the same run
within a group at length $\ell$. Indeed, the latter run determines
$p_{i+1}$, the length-$\ell$ prefix at $i+1$, and the label $c_{i+1}$.
Prepending this label determines both the longer prefix and, by
\eqref{eq:back}, the gap $p_i$. This gives at least
$q_{\ell+1}-2(r+1)-1$ ordinary runs, proving~\eqref{eq:tel}.

\emph{Summation.}
Let $a=\lceil D/2\rceil$. Since $|W|\le BD$ and $\ell\ge D/2$,
Lemma~\ref{lem:local} gives $J_\ell=O(B^2)$. The window and $Q_D$
are fixed as $\ell$ ranges from $a$ to $D$. Summing~\eqref{eq:tel}
cancels all intermediate terms $q_\ell$, giving
\[
 (D-a+1)Q_D\le q_a-q_{D+1}+(D-a+1)\bigl(2r+3+O(B^2)\bigr).
\]
Since $q_a\le |W|\le BD$ and $D-a+1\ge D/2$, the result follows.
\end{proof}

For the window $[21,32]$ above, $q_4=q_5=6$ and $T_4=7$.
The only change contributing to $J_4$ is between starts 22 and 27
in gap 16. The two rows at 23 and 28 in gap 29 contribute just
one ordinary run to $T_4$.

We now choose $B$ so that the $O(B^2)$ term costs at most $O(r)$
per range while the number of ranges is $O(\log n/\log(2+r))$.

\begin{theorem}\label{thm:upper}
For any string $T$ of length $n\ge2$ and any string $T'$ obtained
from $T$ by a single-character edit, we have, for either BWT convention,
\[
                  r(T')=O\left(r\,\frac{\log n}{\log(2+r)}\right).
\]
\end{theorem}
\begin{proof}
Use $B=\max\{2,\lfloor\sqrt r\rfloor\}$ and take $D=1,B,B^2,\ldots$,
stopping with the first $D\ge m'$. Since $Q\le1+\sum_D Q_D$, it suffices to bound the contribution of
each range. This is $O(r)$ by
Lemma~\ref{lem:band}. The number of ranges is
$O(1+\log m'/\log B)=O(\log n/\log(2+r))$ since $m'\le n+2$ and
$r\le n+1$. Including the possible row with $s_i=0$ and
using~\eqref{eq:merge} completes the proof.
\end{proof}

\section{Lower bound on the multiplicative sensitivity}\label{sec:records}

In Figure~\ref{fig:rows}(a), the rows starting at 27 and 14 are consecutive
and have label $\one$. After the substitution, their ranks are 15 and 12.
The rows of ranks 13 and 14 now separate them by two $\zero$'s.
Thus we obtain three runs from the labels $\bits{1001}$ in this interval.

To obtain many alternations, we make $t$ rows with the same label
cross each of several run boundaries. Between any two successive
crossings we need a row of another label. An alternating subsequence
of $2t-1$ labels gives at least $2t-2$ changes, regardless of any
other rows between them.

To obtain alternations at several boundaries, we use an integer alphabet.
In this section we control how far the rows move. In Section~\ref{sec:many}
we show that the same boundaries are crossed repeatedly. Appendix~\ref{sec:binary}
transfers the construction to binary strings with exactly $r$ runs
before the edit. In the main case $M=\Theta(r)$ and
$t=\Theta(\log n/\log r)$, giving the lower bound of Theorem~\ref{thm:main}.

\paragraph{Five rows at one boundary.}
In our running example for the construction, the run of symbol 2
begins at rank 3772. Three rows labeled 2 move to the left of the
preceding gap $x_2=3771$. They may still belong to the same run.
Two rows labeled 1 separate them as follows.
\[
\begin{array}{@{}lrrrrr@{}}
\toprule
\text{Distance left of }x_2&204&170&35&30&6\\
\text{Gap}&3567&3601&3736&3741&3765\\
\text{Label}&\mathbf2&1&\mathbf2&1&\mathbf2\\
\bottomrule
\end{array}
\]
The gaps alone determine the order of these rows after the edit.
We next derive the crossing distances. Example~\ref{ex:records}
will give the full calculation for the five rows.

\subsection{A string whose LF mapping is a translation}
We choose the last column $L$ first. Giving each symbol a single
run will turn backward extension into a minimum operation. Giving
the last $M$ runs the same length $P$ will let us compute the
position within any of these runs modulo $P$.

We use parentheses when necessary to distinguish an integer
symbol from a sequence of digits. Typewriter digits denote bits.
For $h>0$, let $\res{z}{h}$ be the representative of $z$ modulo $h$
in $\{1,\ldots,h\}$. In particular $\res{0}{h}=h$. This convention
allows us to number both ranks and positions within a run from $1$.
Let $M,P,s$ be positive integers with $s<P$. The case $M=1$ will give alternations at a single boundary. Let
\[
             D=P+s,\qquad N=MP+D,
\]
and assume $\gcd(D,MP)=1$. Subtracting $D$ moves us back one
whole run length and a further $s$ positions. Here $D$ is
independent of the parameter in Section~\ref{sec:upper}. Consider
\begin{equation}\label{eq:L}
          L=M^{D-1}\,(M+1)\,0^P\cdots(M-1)^P .
\end{equation}
Moving the first $D$ characters of $L$ to the end gives the sorted
first column $F$. This move preserves the order of equal characters,
so stable matching gives $\LF(y)=\res{y-D}{N}$.

The last $M$ runs all have length $P$. In particular, the run of
symbol $b$ occupies ranks $x_b+1,\ldots,x_b+P$ where
\[
                 x_b=D+bP\qquad(0\le b<M).
\]
Since $M+1$ occurs only once, we choose the rotation ending with
$M+1$ as our reference string. We have the following lemma.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:reference}
There exists a string $X=A(M+1)$ of length $N$ with $\BWT(X)=L$.
For any $0\le i<N$, the row starting at position $N-i$ has rank
\[
                  y_i=\res{-iD}{N}.
\]
In particular $y_0=N$, $y_1=MP$, and $y_{N-1}=D$.
\end{lemma}
\begin{proof}
Since $\gcd(D,N)=1$, the translation visits every rank exactly once.
We define $X$ by $X[N-i]=F[y_i]$. In particular, $X[N]=F[N]=M+1$.
The character preceding the row at rank $y_i$ is
$F[y_{i+1}]=L[y_i]$, with indices taken cyclically.

To check the proposed order, take two rows of ranks $y<y'$.
If their first characters differ, the sorted column $F$ orders
them correctly. Otherwise, removing the common first character
takes us to ranks $\LF^{-1}(y)<\LF^{-1}(y')$ by stable matching.
Repeating this argument leads to a mismatch, since $M+1$ occurs
only once. Thus the proposed order is lexicographic.
\end{proof}
\par
For instance, let $M=1$, $P=13$, and $s=8$, so $N=34$ and $D=21$.
Then $L=1^{20}2\,0^{13}$. In $A2$, replacing $2,1,0$ by $\$,\zero,\one$, respectively,
reverses the lexicographic order and yields Figure~\ref{fig:rows}(a).
Position 27 is $34-7$ here. Its rank is $y_7=23$, corresponding to
rank $35-23=12$ in the figure.
\subsection{The effect of changing a suffix}\label{sec:mintail}
To deal with the three operations in a uniform manner, we first
replace a suffix of $X$ by an arbitrary infinite string. We show
that it suffices to bound the gap of this string in the original
order. In Appendix~\ref{sec:binary} we verify the same bound for all
three operations.

In what follows, $i$ denotes the distance from the last position
of $X$, so that a backward extension increases $i$ by one.
We use $h=1$ in the main construction and also allow $h=2$ in
Appendix~\ref{sec:small}. We replace $X[N-h..N]$ by any infinite
string $Q_h$ over an ordered alphabet extending the integer alphabet.
For any $h<i\le N-1$, let
\[
 Q_i=\underbrace{A[N-i..N-h-1]}_{\text{unchanged part}}\,Q_h.
\]
We track the two rows that start at the same position $N-i$.
\[
\begin{array}{@{}lll@{}}
\toprule
 \text{Row} & \text{Quantity} & \text{How it is measured}\\
\midrule
 \text{Old row of }X & y_i & \text{its rank among the old rows}\\
 \text{New row }Q_i & p_i & \text{number of old rows smaller than }Q_i\\
\bottomrule
\end{array}
\]
Note that both $y_i$ and $p_i$ are defined with respect to the
old rows. Thus we can compute their difference $d_i=y_i-p_i$
without comparing two new rows.

For example, in the binary construction of Appendix~\ref{sec:binary},
a block $\zero^v\one$ represents the integer $v-1$. Each edit
in~\eqref{eq:three} changes the last block $\zero^M\one$ into a
tail beginning with $\zero^{M-1}\one$. Thus $Q_1$ starts with $M-2$.
Only the first $(M-1)P$ old rows can start with a symbol at most
$M-2$, so $p_1\le (M-1)P$ regardless of the rest of the tail.

If $w(y)$ is the one-based position of $y$ within its run in $L$,
then, whenever $d_h\ge0$,
\begin{equation}\label{eq:min}
                  d_{i+1}=\min\{d_i,w(y_i)\},
                      \qquad h\le i<N-1 .
\end{equation}
Indeed, prepend $c=L[y_i]$ to both rows. Subtracting the two
backward-extension formulas gives
\[
 d_{i+1}
 =\big(C_c+\occ_c(y_i)\big)-\big(C_c+\occ_c(p_i)\big)
 =\occ_c(y_i)-\occ_c(p_i).
\]
If $p_i\le y_i$, the last expression counts the copies of $c$ in
$L[p_i+1..y_i]$. This interval ends in the only run of $c$.
It contains either $d_i$ copies if it stays inside the run, or
$w(y_i)$ copies if it extends past the left boundary. This proves
\eqref{eq:min} and preserves nonnegativity.

\Needspace{8\baselineskip}
\paragraph{A drop measures a crossing.}
Suppose $y_i=x_b+w$ with $1\le w\le P$. Of the $d_i$ positions
we move to the left, the first $w$ take us to the boundary $x_b$.
Thus $p_i<x_b$ exactly when $d_i>w$, i.e., when the minimum drops.
If the drop is $\rho=d_i-d_{i+1}>0$, then $d_i=w+\rho$ and
\begin{equation}\label{eq:drop}
                p_i=y_i-d_i=(x_b+w)-(w+\rho)=x_b-\rho .
\end{equation}
The drop at step $i$ tells us the crossing distance of $Q_i$,
even though the updated minimum is used only at the next step.
\par
Consider the substitution in Figure~\ref{fig:rows}, where $h=2$.
Our index $i$ is now $34$ minus the starting position in that figure.
No old row equals a new row since the substitution changes the number
of ones. Reversing the alphabet order therefore gives $p_2=34-34=0$
and $p_7=34-16=18$ for starts 32 and 27. Thus $d_7=23-18=5$.
Since $w(y_7)=23-21=2$, we have $d_8=2$. The drop of three is
the distance $21-18$ past the boundary.

This example illustrates a single crossing. To obtain repeated
crossings in Section~\ref{sec:many}, we will need $P>4s$, whereas
here $P=13$ and $s=8$. We now return to the five rows at the beginning of this section.
\Needspace{13\baselineskip}
\paragraph{The crossing at gap 3567.}
Take $M=4$, $P=1189$, $s=204$. Then $D=1393$, $N=6149$, and
$x_2=3771$. Suppose $h=1$ and $p_1\le3P$, so $d_1\ge P$.
The first few steps of~\eqref{eq:min} give $d_6=373$. At step 6,
$y_6=3940=x_2+169$, so the minimum drops to $169$.
The gap uses the difference $d_6$ \emph{before} this drop.
\begin{center}
\begin{tikzpicture}[x=.031cm,y=1cm]
 \fill[paleB] (0,.02) rectangle (204,.45);
 \fill[lightB] (204,.02) rectangle (373,.45);
 \draw[inkB] (0,0)--(373,0);
 \foreach \x in {0,204,373} \draw[inkB] (\x,-.09)--(\x,.52);
 \node[smallB,below] at (0,-.12) {$p_6=3567$};
 \node[smallB,below] at (204,-.12) {$x_2=3771$};
 \node[smallB,below] at (373,-.12) {$y_6=3940$};
 \node[smallB,text=rustB] at (102,.24) {Drop $204$};
 \node[smallB,text=accentB] at (288.5,.24) {Within run $2$ \quad $w=169$};
 \draw[arrowB] (373,.78)--node[tagB] {$d_6=373$} (0,.78);
\end{tikzpicture}
\end{center}
The first $169$ positions take us to the boundary. The remaining
$373-169=204$ give the crossing distance. Thus
$p_6=3940-373=3771-204=3567$.

\Needspace{18\baselineskip}
\subsection{LF steps that decrease the minimum}
At a rank $y_i<D$, the position within the first run is
$w(y_i)=y_i\ge d_i$, since $p_i\ge0$. Thus~\eqref{eq:min} leaves
$d_i$ unchanged. Rank $D$ occurs only at the end of the walk.
We can therefore restrict attention to ranks above $D$.

We index \emph{all} LF steps by $i$ and number the \emph{visits to
ranks above $D$} by $e$, starting with $i=e=0$ at rank $N$.
At visit $e$ let $b_e$ be the run number and $W_e$ the position
within that run. For the above example we have
\[
\begin{array}{@{}lrrrrrrrr@{}}
\toprule
 \text{LF step }i&0&1&2&3&4&5&6&7\\
 \text{Old rank }y_i&6149&4756&3363&1970&577&5333&3940&2547\\
 \text{Visit }e&0&1&2&3&\text{---}&4&5&6\\
\midrule
 \text{Run }b_e&3&2&1&0&\text{---}&3&2&0\\
 \text{Position }W_e&1189&985&781&577&\text{---}&373&169&1154\\
\bottomrule
\end{array}
\]
Step 4 visits rank $577<D$ and leaves the minimum unchanged.
Thus the crossing at step 6 occurs at visit 5. The following lemma
allows us to work with visit indices alone.

\begin{lemma}\label{lem:process}
In the walk $y_0,\ldots,y_{N-1}$, the ranks greater than $D$, in
order, are $D+v_e$ for $0\le e<MP$, where
\begin{equation}\label{eq:W}
 v_e=\res{-eD}{MP}=b_eP+W_e,\qquad
 W_e=\res{-es}{P},\qquad 0\le b_e<M .
\end{equation}
Suppose either that $h=1$ and $p_1\le (M-1)P$, or that $M=1$,
$h=2$ and $p_2\le P$. Just after processing $D+v_1$, the difference
is $W_1=P-s$. From then on it is the minimum of the $W_e$ processed
so far.
\end{lemma}
\begin{proof}
At a rank above $D$ we subtract $D$, and at a rank below $D$
we add $MP$. On reaching visit $e$ we have made $e$ subtractions
and $c=i-e$ additions. Hence
\[
 y_i=N-eD+cMP=D+\underbrace{(c+1)MP-eD}_{v_e}.
\]
Since $1\le v_e\le MP$, we obtain $v_e=\res{-eD}{MP}$.
Taking the positive residue modulo $P$ gives $W_e$ in~\eqref{eq:W}.
The same bounds on $v_e$ give $cMP\le eD<(c+1)MP$.
This recovers the LF step from the visit index alone,
\[
                   i=e+\lfloor eD/(MP)\rfloor .
\]

\emph{Starting the minimum.}
For $h=1$ the hypothesis gives $d_1=MP-p_1\ge P$.
If $M\ge2$, visit $1$ occurs at step $1$. If $M=1$, we skip
$y_1=P$ and reach visit $1$ at $y_2=2P>D$. In this case $d_2=P$
for $h=1$, and $d_2\ge P$ for $h=2$ by hypothesis.
Thus at visit $1$ the minimum drops to $W_1=P-s$ in all cases.
Only visits above $D$ can lower it further, so~\eqref{eq:min}
gives the claimed running minimum.
\end{proof}

\section{Repeated crossings of many run boundaries}\label{sec:many}

Our aim is to obtain the same $t$ crossing distances in each of
the last $M$ runs. By~\eqref{eq:drop}, a crossing of distance $R$
occurs whenever the running minimum decreases by $R$. For example,
visits $2,3,4,5$ in the table preceding Lemma~\ref{lem:process} decrease the minimum by 204 in runs $1,0,3,2$, respectively.
For each of these four runs, we now seek a visit at which the
minimum decreases by 35.

\subsection{Choosing the crossing distances}

Recall that $W_e=\res{-es}{P}$. In our example, $6s=P+35$.
Thus advancing six visits decreases the position within a run
by 35 whenever the old position exceeds 35. Similarly,
$35s=6P+6$, so advancing 35 visits can decrease the position by 6.
We will choose the spacings and the distances together, and then
show that the selected visits decrease the \emph{minimum} by these
distances.

Let $a$ be the least integer at least $\max\{6,M+2\}$ with
$a\equiv-2\pmod M$. Thus $a=\Theta(M)$. The congruence will ensure
that the selected visits go through the run indices in steps of
$1$ or $-1$ modulo $M$. We use the two recurrences
\begin{equation}\label{eq:mainparam}
\begin{aligned}
 U_{-1}&=0,\quad U_0=1, & U_{j+1}&=aU_j-U_{j-1} &&(j\ge0),\\
 R_0&=P,\quad R_1=s, & R_{j+1}&=aR_j-R_{j-1} &&(j\ge1).
\end{aligned}
\end{equation}
Here $U_{j-1}$ is the spacing between visits for distance $R_j$.
We assume throughout this section that $t\ge2$ and
\begin{equation}\label{eq:ratio}
                  R_j>4R_{j+1}>0\qquad(0\le j\le t).
\end{equation}
For instance, we can take $P=U_{t+1}$ and $s=U_t$, so that
$R_j=U_{t+1-j}$ for $0\le j\le t+1$. Indeed, $U_{j+1}>4U_j$ for
$j\ge0$ by induction. We allow other choices of $P,s$ in order
to attain a given length in Appendix~\ref{sec:small}.
For $M=4$, $a=6$ and $t=3$, this first choice gives
\[
\begin{array}{@{}lrrrrr@{}}
 j&0&1&2&3&4\\ \midrule
 U_j&1&6&35&204&1189\\
 R_j&1189&204&35&6&1
\end{array}
\]

For fixed $1\le j\le t+1$, abbreviate
$u=U_{j-1}$, $v=U_{j-2}$, $R=R_j$ and $S=R_{j-1}$.
The recurrences give
\begin{equation}\label{eq:det}
                       us=vP+R,\qquad uS-vR=P .
\end{equation}
The first identity follows by induction on $j$. In the second, the
left-hand side is unchanged when we increase $j$ by one, and equals
$P$ for $j=1$. Consecutive $U_j$'s are coprime by the same recurrence.
We also have $P=U_tR_t-U_{t-1}R_{t+1}>4U_t$, since
$R_t\ge4R_{t+1}+1$ and $R_{t+1}\ge1$.

\subsection{Selecting one crossing in each run}

Assume the initial gap condition of Lemma~\ref{lem:process}.
For a drop of $R$ at visit $e$, we need an earlier value $W_e+R$
and must exclude smaller values before $e$. Since $us\equiv R\pmod P$,
we have $W_{e-u}=W_e+R$ whenever $e\ge u$ and $W_e+R\le P$.

For every visit $f$, the integer $uW_f+fR$ is a positive multiple
of $P$, since $W_f\equiv-fs\pmod P$. We look for visits $e$ attaining
the smallest such multiple, $P$. Indeed, if $uW_e+eR=P$, then
$uW_f+fR\ge P$ implies $W_f\ge W_e+R$ for all $f\le e-u$.
Only the $u-1$ intervening visits remain to be checked.

The second identity in~\eqref{eq:det} gives a family of candidates.
For any integer $k$ we have
\[
             u(S-kR)+(ku-v)R=uS-vR=P.
\]
This suggests choosing $e=ku-v$ with $W_e=S-kR$.
We take $M$ consecutive values of $k$, starting at 2 so that
$e-u$ is positive.

\begin{lemma}\label{lem:cross}
For $1\le j\le t$, the $M$ visits
\begin{equation}\label{eq:pick}
                         e=ku-v,\qquad 2\le k\le M+1
\end{equation}
visit each run $b\in\{0,\ldots,M-1\}$ once. At each such visit,
the preceding minimum is $W_{e-u}=W_e+R_j$.
Thus the row at this visit has gap $x_b-R_j$ and label $b$.
\end{lemma}
\begin{proof}
Since $U_j=au-v$ and $a\ge M+2$, we have
$1\le e-u<e<U_j\le U_t$. Also $S/R=a-R_{j+1}/R_j>a-1\ge M+1$,
so $0<S-kR<S-(k-1)R\le P$. By~\eqref{eq:det},
$us\equiv R$ and $vs\equiv S$ modulo $P$, including $j=1$
when $v=0$ and $S=P$. Thus $-es\equiv S-kR\pmod P$, giving
\begin{equation}\label{eq:cert}
             W_e=S-kR,\qquad W_{e-u}=W_e+R,\qquad uW_e+eR=P.
\end{equation}

\emph{The preceding minimum.}
As observed above, $W_f\ge W_e+R$ for $0\le f\le e-u$.
Suppose that $e-u<f<e$ and $W_f<W_e+R$. Then
\[
             0<uW_f+fR<P+uR<2P,
\]
where $uR<P$ follows from $uW_e+eR=P$ and $e>u$.
Hence $uW_f+fR=P$. For any visit $z$, we have $W_z=m_zP-zs$
for an integer $m_z$, and thus
$uW_z+zR=(um_z-zv)P$ by~\eqref{eq:det}.
It follows that $um_f-fv=um_e-ev=1$.
Since $\gcd(u,v)=1$, we obtain $f\equiv e\pmod u$,
contradicting $e-u<f<e$. Thus $W_{e-u}$ is the preceding minimum.
Lemma~\ref{lem:process} and~\eqref{eq:drop} give the claimed gap.

\emph{The run indices.}
Increasing $k$ by one subtracts $uD=(u+v)P+R$ from $v_e$ modulo
$MP$, while $W_e$ decreases by $R$. Thus the change in $b_e$ is
$-(u+v)$ modulo $M$. By induction on $i$,
$U_i\equiv(-1)^i(i+1)\pmod M$ since $a\equiv-2\pmod M$.
Hence the change is $(-1)^j$ modulo $M$, and all $M$ indices occur.
\end{proof}
\paragraph{The four crossings of distance 35.}
For $M=4$ and $j=2$ we have $u=6$, $v=1$, $S=204$, and $R=35$.
The visits in~\eqref{eq:pick} are six apart.
\[
\begin{array}{@{}lrrrr@{}}
\toprule
 k&2&3&4&5\\ \midrule
 \text{Visit }e=6k-1&11&17&23&29\\
 \text{Run }b_e&3&0&1&2\\
 \text{Preceding minimum }W_{e-6}&169&134&99&64\\
 \text{New minimum }W_e&134&99&64&29\\
\bottomrule
\end{array}
\]
Each column gives a drop of 35. The run indices are $3,0,1,2$,
so each of the last $M$ runs is visited exactly once. In the last column,
visit 29 occurs at LF step $29+\lfloor29D/(MP)\rfloor=37$.
Its old rank is $x_2+29=3800$, giving gap $3800-64=3736$.
\subsection{Rows separating consecutive crossings}

For $M\ge2$ we use boundaries $1\le b<M$, and for $M=1$ we use
$b=0$. To separate the crossings at $x_b-R_j$ and $x_b-R_{j+1}$,
we choose an old rank just to the right of the former gap and
show that its shift is too small to cross that gap.

\begin{lemma}\label{lem:sep}
For each boundary $b$ used above and $1\le j<t$, the row with
old rank $z=x_b-R_j+R_{j+1}$ has new gap strictly between
$x_b-R_j$ and $x_b-R_{j+1}$. Its label is $b-1$ for $b>0$ and
$1$ for $b=0$.
\end{lemma}
\begin{proof}
For $b>0$, $z$ lies in run $b-1$ since $R_j\le s<P$.
For $M=1$, $P<z<D$ gives label 1.

Let $y_i=z$. Since $z-(x_b-R_j)=R_{j+1}$, we need $d_i<R_{j+1}$.
By Lemma~\ref{lem:process}, an earlier visit $f$ with $W_f<R_{j+1}$
suffices. We seek $W_f=R_{j+1}-R_{j+2}$. By~\eqref{eq:det},
\[
 R_{j+1}-R_{j+2}\equiv -(U_{j+1}-U_j)s\pmod P .
\]
Thus $f=U_{j+1}-U_j$ gives $W_f=R_{j+1}-R_{j+2}\in(0,R_{j+1})$.
In the example following Lemma~\ref{lem:cross}, visit 29 gives the
crossing at $x_2-R_2$. For $j=1$ we use the same visit $f=35-6=29$
to bound the shift of the separating row, since $W_{29}=29<35=R_2$.

It remains to show that visit $f$ precedes step $i$. Let $e$ be the
number of visits before this step. Each visit subtracts $D$ and each
other step adds $MP$, so $z\equiv D-es\pmod P$. By~\eqref{eq:det},
$D-z\equiv R_j-R_{j+1}\equiv (U_{j-1}-U_j)s\pmod P$.
Since $\gcd(P,s)=1$, we have $e\equiv U_{j-1}-U_j\pmod P$.
Hence $e\ge P-(U_j-U_{j-1})>P-U_t$. Thus the row occurs late
in the LF order. Since $P>4U_t$, we have $f<U_t<P-U_t<e$.
It follows that $0\le d_i\le W_f<R_{j+1}$ and
\[
          x_b-R_j<z-d_i\le z<x_b-R_{j+1}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:alternations}
Under the assumptions of Lemma~\ref{lem:process} and~\eqref{eq:ratio},
the sequence of labels $A[N-i-1]$ of $Q_i$ in lexicographic order,
$h<i\le N-2$, contains $\max\{1,M-1\}$ disjoint alternating
subsequences of length $2t-1$ in disjoint intervals.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:cross} and~\ref{lem:sep} give the alternating labels for each boundary.
The selected steps avoid $y_0,y_1$ and, for $M=1$, also $y_2$,
since visit 1 then occurs at step 2. None has rank $y_{N-1}=D$.
Thus all the preceding labels belong to the unchanged part of $A$.
Increasing gaps imply increasing rows $Q_i$. Different boundaries
give disjoint gap intervals since $R_1=s<P$.
\end{proof}

\begin{example}\label{ex:records}
For $M=4$, $t=3$ and $b=2$, we have $x_2=3771$.
At each of the three distances the visit for run 2 has $k=5$.
The middle crossing is the one at visit 29 above. By
Lemma~\ref{lem:sep}, the separating ranks are $3771-204+35=3602$
and $3771-35+6=3742$. Both occur after visit $P-U_3=985$,
where $W_{985}=1$ since $204s\equiv1\pmod{1189}$.
Thus their shifts are both one.
\[
\begin{array}{@{}lrrrrr@{}}
\toprule
\text{LF step }i&6&37&218&6111&6142\\
\text{Old rank }y_i&3940&3800&3776&3742&3602\\
\text{Difference }d_i&373&64&11&1&1\\
\text{Gap }p_i&3567&3736&3765&3741&3601\\
\text{Label}&2&2&2&1&1\\
\bottomrule
\end{array}
\]
In increasing gap order, the labels of these five rows are
$2,1,2,1,2$, as shown in Figure~\ref{fig:crossing}.
\end{example}

\begin{center}\captionsetup{hypcap=false}
\begin{tikzpicture}[x=1cm,y=.92cm]
\node[smallB,anchor=east] at (2.1,2.05) {Old rank above $x_2$};
\node[smallB,anchor=east] at (2.1,1.35) {Boundary $x_2$};
\node[smallB,anchor=east] at (2.1,.72) {Old rank below $x_2$};
\node[smallB,anchor=east] at (2.1,-.36) {New gap};
\node[smallB,anchor=east] at (2.1,-1) {Label};
\draw[inkB!70,line width=.6pt] (2.35,1.35)--(13.15,1.35);
\node[tagB] at (5.6,1.35) {$3771$};
\node[tagB] at (9.9,1.35) {$3771$};
\foreach \x/\r/\d/\g in {3.45/169/373/204,7.75/29/64/35,12.05/5/11/6}{
  \node[fill=lightB,rounded corners=1.5pt,minimum width=16mm,minimum height=5mm,text=inkB] at (\x,2.05) {$+\r$};
  \draw[arrowB,draw=accentB,line width=.85pt] (\x,1.78) -- (\x,-.08);
  \node[tagB,anchor=west,text=accentB] at (\x+.05,.56) {$-\d$};
  \node[text=inkB] at (\x,-.36) {$-\g$};
  \node[draw=accentB,fill=lightB,rounded corners=1pt,inner sep=2pt,minimum width=12mm,text=accentB] at (\x,-1) {$\mathbf{2}$};}
\foreach \x/\r/\g in {5.6/169/170,9.9/29/30}{
  \node[fill=coolB,rounded corners=1.5pt,minimum width=16mm,minimum height=5mm,text=inkB] at (\x,.72) {$-\r$};
  \draw[arrowB,densely dashed,draw=inkB,line width=.8pt] (\x,.46) -- (\x,-.08);
  \node[tagB,anchor=west] at (\x+.06,.22) {$-1$};
  \node[text=inkB] at (\x,-.36) {$-\g$};
  \node[fill=coolB,inner sep=2pt,minimum width=12mm,text=inkB] at (\x,-1) {$1$};}
\end{tikzpicture}
\captionof{figure}{Ranks and gaps relative to $x_2=3771$. Solid arrows cross
the boundary. The row in the middle column moves from rank
$3771+29$ to gap $3771-35$. Dashed arrows mark the separating rows.}\label{fig:crossing}
\end{center}
\Needspace{11\baselineskip}
\paragraph{From alternating labels to Theorem~\ref{thm:main}.}
In Appendix~\ref{sec:binary} a larger integer is encoded by a longer
sequence of zeros followed by $\one$. This reverses the order of the
rows at block boundaries. The \emph{preceding} symbols 2 and 1 in
Figure~\ref{fig:crossing} become $\bits{0001}$ and $\bits{001}$,
respectively. Both end in $\one$, so all five labels are now equal.
Shifting each start three bits to the left prepends
$\bits{001}$ to every row, preserving their order. The preceding
bit is now $\zero$ inside $\bits{0001}$ and $\one$ at the end of the
previous block for $\bits{001}$. Hence we obtain $\bits{01010}$
(Figure~\ref{fig:path}).

The construction gives at least $1+\max\{1,M-1\}(2t-2)$ runs for
all three edits. Table~\ref{tab:cases} summarizes how we attain the
required $n,r$. Appendix~\ref{sec:binary} completes the proof.

\Needspace{21\baselineskip}
\section{Upper bound on the additive sensitivity}\label{sec:slack}

Recall that $d=n+\eta-r$ is the number of pairs of equal adjacent characters
in the original BWT, including overlapping pairs. Here $\eta=0$
for $\rc$ and $\eta=1$ for $\rs$. We bound $|r(T')-r(T)|$ by
finding a long common subsequence of the two BWTs.
\begin{theorem}\label{thm:diff}
Let $T$ be any string of length $n\ge2$, and let $T'$ be any string
obtained from $T$ by a single-character edit. If $r=r(T)\le n$,
then we can obtain a common subsequence of the two BWTs by deleting
$O(\sqrt{n-r}+\log n)$ characters from each of them. In particular,
\[
                    |r(T')-r(T)|=O(\sqrt{n-r}+\log n).
\]
For $r=n+1$ both bounds are $O(\log n)$.
\end{theorem}

We call a pair of rows a \emph{visible inversion} if their labels
are distinct and their relative order changes after the edit.
We first remove rows starting near the edited position. A visible
inversion among the remaining rows implies that a long substring
ending just before the edited position has another occurrence.
Lemma~\ref{lem:window} handles overlapping occurrences together.
Lemma~\ref{lem:copies} relates the number of disjoint occurrences
to $d$ and hence to $r$.

\paragraph{A visible inversion.}
In Figure~\ref{fig:rows}, the rows starting at 27 and 22 share gap 16 after the
edit. How do we determine their order? Before the edit, both start with
$\bits{0100101}$. The next character is $\$$ at start 27 and $\zero$ at
start 22. After the edit, their sixth bits are $\one$ and $\zero$, respectively.
Thus the row at 27 moves past the row at 22 (Figure~\ref{fig:invert}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=-.52cm,font=\small,inner sep=1pt]
\foreach \x/\heading in {0/{Before substitution},9.45/{After substitution}}{
 \begin{scope}[shift={(\x,0)}]
 \node[font=\small\bfseries] at (2.8,-1.05) {\heading};
 \draw[inkB,semithick] (0,-.45)--(5.65,-.45);
 \foreach \col/\s in {.44/Rank,1.5/Start,2.62/BWT,4.47/First 8 characters}
   \node[font=\footnotesize] at (\col,.13) {\s};
 \draw[inkB!60] (0,.68)--(5.65,.68);
 \draw[inkB,semithick] (0,5.75)--(5.65,5.75);
 \end{scope}}
\newcommand{\invrow}[6]{%
 \begin{scope}[shift={(#1,0)}]
 \node at (.44,#2) {#3};
 \node at (1.5,#2) {#4};
 \node[fill=coolB,minimum width=7.5mm,minimum height=4.55mm] at (2.62,#2) {$\bits{#5}$};
 \node[font=\small\ttfamily] at (4.47,#2) {#6};
 \end{scope}}
\invrow{0}{1.2}{12}{27}{1}{01001\underline{\textbf{0}}1\$}
\invrow{0}{2.2}{13}{14}{1}{01001010}
\invrow{0}{3.2}{14}{1}{\$}{01001010}
\invrow{0}{4.2}{15}{22}{0}{01001010}
\invrow{0}{5.2}{16}{9}{0}{01001010}
\invrow{9.45}{1.2}{11}{1}{\$}{01001010}
\invrow{9.45}{2.2}{12}{14}{1}{01001010}
\invrow{9.45}{3.2}{13}{9}{0}{01001010}
\invrow{9.45}{4.2}{14}{22}{0}{01001010}
\invrow{9.45}{5.2}{15}{27}{1}{01001\underline{\textbf{1}}1\$}
\foreach \u/\v in {2.2/2.2,3.2/1.2,5.2/3.2}
 \draw[arrowB,draw=black!65,densely dashed] (5.71,\u)--(9.37,\v);
\draw[arrowB,draw=rustB,thick] (5.71,4.2)--(9.37,4.2);
\draw[arrowB,draw=accentB,very thick,preaction={draw=white,line width=2.5pt}]
 (5.71,1.2)--(9.37,5.2);
\end{tikzpicture}
\caption{Five rows from Figure~\ref{fig:rows}. Each arrow joins rows with the
same starting position. Two arrows cross if the rows exchange order.
The inversion is visible if the labels differ, as for starts 27 and 22
(solid arrows). The inversion of starts 27 and 14 is not visible.
The underlined bit is at position 32.}\label{fig:invert}
\end{figure}

\subsection{Pairs of rows whose relative order changes}\label{sec:inversions}

Recall that $X$ and $Y$ denote the strings before and after the
edit, including the endmarker if present. Since we can rotate $X$ and $Y$
independently, we may assume that $X=Cx$ and $Y=Cy$, where
$|x|,|y|\le1$. If present, the endmarker occurs in $C$.
Let $M=|C|$ and let $W$ be the reversal of $C$. As in Lemma~\ref{lem:window}, we
number positions starting at $0$ and use half-open intervals.
In each string we exclude the first position of $C$ and the
position outside $C$, if any. Each remaining position corresponds to
a row of $X$ and a row of $Y$. We denote this position by the length
$j$ of the suffix of $C$ starting there. Thus the two rows have the
same label, namely $W[j]$ for $1\le j<M$.

Suppose starts indexed by $j$ and $j+s$ with $s>0$ have different
labels and exchange order. The shorter suffix must be a prefix of the
longer, since otherwise a mismatch inside $C$ already decides the
order. Reading backward gives
\[
 W[0..j)=W[s..s+j),\qquad W[j]\ne W[s+j].
\]
Thus if $\ell_s$ denotes the longest common prefix length of $W$ and
$W[s..M)$, every such inversion has endpoints
\begin{equation}\label{eq:inv}
                    \{\ell_s,s+\ell_s\},\qquad s+\ell_s<M.
\end{equation}
For Figure~\ref{fig:invert}, rotate both strings to start at position 33.
Then $C=\one\$U$ with $U$ as in Table~\ref{tab:site}. In order of old rank,
the starts $27,14,1,22,9$ correspond to suffixes of $C$ of lengths
$5,18,31,10,23$, respectively. The two solid arrows give $j=5$ and
$j+s=10$. Indeed, $W[0..5)=W[5..10)=\bits{10010}$ and $W[5]=\one\ne\zero=W[10]$.
Thus $\ell_5=5$, and the only possible pair at offset 5 is $\{5,10\}$.

\paragraph{From inversions to a vertex cover.}
Make one vertex for each $j\in[1,M)$, representing one row in each
string. Join two vertices if their rows exchange order and their labels
differ. By~\eqref{eq:inv}, each offset $s$ gives at most one edge.
A vertex cover is a set of vertices meeting every edge. Deleting both
rows of each chosen vertex removes every inversion of different labels.
The remaining rows may still change order, but only equal labels can
pass one another. Hence we obtain the same sequence on both sides.
\par
The crossings of arrows with different labels in Figure~\ref{fig:invert}
give all four edges, $\{5,10\}$, $\{5,23\}$, $\{5,31\}$, and $\{18,31\}$.
Vertices 5 and 31 cover them all. Removing the corresponding original starts 27 and 1,
in addition to the excluded starts 32 and 33, leaves the same label sequence
$\one^{11}\zero^{19}$ in both BWT columns of Figure~\ref{fig:rows}.
\par
Let $H=\lceil\log_{4/3} n\rceil$ and $L=H+u$ for a positive
integer $u$ to be chosen later. We first include all vertices $j<L$.
By~\eqref{eq:inv},
each remaining edge satisfies $\ell_s\ge L$. Thus $W[0..L)$
occurs in $W$ starting at position $s$. Let $s_1$ be the smallest
such offset. We group all the remaining offsets in $[s_1,s_1+L)$
and repeat this procedure for the offsets at least $s_1+L$.
The first offsets of the groups give pairwise disjoint occurrences
of $W[0..L)$. Reversing these occurrences gives pairwise disjoint
occurrences of the same substring of length $L$ in $C$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \b/\e/\c in {0/4.4/accentB,5.5/9.9/inkB}{
    \draw[draw=\c,fill=\c!7] (\b,0) rectangle (\e,.44);
    \draw[draw=\c,very thick] (\b,-.15)--(\b,.53);
    \node[smallB,text=\c] at (\b+2.2,.83) {At most three vertices};
 }
 \foreach \x in {0,.65,1.65,2.8,3.6,5.5,6.0,7.05,7.9,8.4,9.6}
    \fill[inkB] (\x,.22) circle (1.7pt);
 \node[smallB,anchor=east] at (-.25,.22) {Offsets $s$};
 \node[smallB,anchor=east] at (-.25,-.63) {Chosen starts};
 \node[smallB] at (0,-.63) {$s_1$};
 \node[smallB] at (5.5,-.63) {$s_2$};
 \draw[arrowB] (0,-.41) -- (0,-.19);
 \draw[arrowB] (5.5,-.41) -- (5.5,-.19);
 \node[smallB] at (2.2,-.63) {$s_2\ge s_1+L$};
 \draw[arrowB] (10.16,.22)--(11.15,.22);
\end{tikzpicture}
\captionsetup{hypcap=false}\captionof{figure}{Grouping the offsets of the uncovered edges.
Each dot is an offset. The shaded intervals have length $L$ and
are disjoint. By Lemma~\ref{lem:window}, three vertices suffice
for all the edges of one interval.}\label{fig:windows}
\end{center}

Thus it remains to bound the number of disjoint occurrences in
terms of $d$. The next lemma is the only place in this argument
where we use the number of runs of the original BWT.

\subsection{Number of disjoint occurrences of a substring}

\begin{lemma}\label{lem:copies}
Let $H=\lceil\log_{4/3}n\rceil$ and $u\ge1$ be integers.
If a string $P$ of length $L=H+u$ has $k$ pairwise disjoint
occurrences in a rotation of $X$, then
\[
                              (k-1)u\le 2d .
\]
\end{lemma}
\begin{proof}
Suppose $k\ge2$. For $1\le t\le L$, let $I_t$ be the interval
of old rows beginning with the length-$t$ suffix of $P$. Let
$c_t=|I_t|$, $a_t=c_t-1$, and let $e_t$ be the number of
equal adjacent pairs within the corresponding BWT interval.

\emph{Which lengths give many equal pairs?}
For $t<L$, the character extending the suffix one position to the
left occurs $c_{t+1}$ times in the interval. The other $c_t-c_{t+1}$
characters separate these occurrences into at most $c_t-c_{t+1}+1$
runs. Consequently
\[
           e_t\ge c_{t+1}-(c_t-c_{t+1}+1)=2a_{t+1}-a_t .
\]
Call $t$ good if $a_{t+1}\ge3a_t/4$. Then $e_t\ge a_t/2$.
Since $a_1\le |X|-1\le n$ and $a_1\ge\cdots\ge a_L\ge k-1\ge1$,
fewer than $H$ steps can fail this test. Otherwise
$a_L<n(3/4)^H\le1$. Thus at least $L-1-(H-1)=u$ lengths are good.

\emph{How can we avoid counting a pair twice?}
Any two intervals of rows specified by prefixes are disjoint or nested.
Among the good intervals keep just the distinct inclusion-maximal
ones, denoted by $\mathcal A$. These intervals are disjoint and
their union contains all rows of all good intervals.

Let $g$ be the number of good lengths. Each good length gives one
start in each of the $k$ disjoint occurrences of $P$. All $kg$ starts
are distinct, including when some of their rows are identical.
Thus the union contains at least $kg$ rows. Since
$|\mathcal A|\le g$, we obtain
\[
      2d\ \ge\ \sum_{I\in\mathcal A}(|I|-1)
        \ \ge\ kg-|\mathcal A|\ \ge\ (k-1)g\ \ge\ (k-1)u .\qedhere
\]
\end{proof}

\paragraph{Nested intervals in Figure~\ref{fig:rows}(a).}
To illustrate the choice of intervals, consider the five disjoint
occurrences of $P=\bits{00101}$ at positions $3,11,16,24,29$.
Here we only illustrate the argument for good lengths, which applies
also to short substrings.
\[
\begin{array}{@{}lccccc@{}}
\toprule
 t & 1&2&3&4&5\\
 \text{Suffix}&\bits{1}&\bits{01}&\bits{101}&\bits{0101}&\bits{00101}\\
 I_t &[22,34]&[9,21]&[30,34]&[17,21]&[4,8]\\
 a_t &12&12&4&4&4\\
 \text{Good}&\text{yes}&\text{no}&\text{yes}&\text{yes}&\text{---}\\
\bottomrule
\end{array}
\]
Since $I_3\subset I_1$, adding $e_1$ and $e_3$ would use some
pairs twice. Keeping only $I_1$ and $I_4$ still accounts for
all $5\cdot3$ starts.

\Needspace{10\baselineskip}
\subsection{A vertex cover for the visible inversions}

\paragraph{Three vertices can be necessary.}
Let $W$ be the string $V=\bits{0000010000001100}$ in the
\hyperref[par:three]{example following Lemma~\ref*{lem:window}}.
Let $C$ be the reversal of $W$ and change $C\zero$ to $C\one$.
For $s=6,7,8$, the next four bits of
the row indexed by $\ell_s$ after the match change from $\bits{0001}$
to $\bits{1001}$. Those of the other row are $\bits{1000}$, $\bits{0100}$,
and $\bits{0010}$, respectively. Hence all three pairs invert.
The offsets lie in one interval of length 4. Since the edges
$\{5,11\}$, $\{6,13\}$, and $\{4,12\}$ are pairwise disjoint,
every vertex cover contains at least three vertices.

\begin{proof}[Proof of Theorem~\ref{thm:diff}]
Let $u\ge1$ be an integer and let $L=H+u$.
Deleting the rows for the vertices $j<L$ costs at most $L-1$ on each
side. If any edges remain, group their offsets as in
Figure~\ref{fig:windows}. There are at most $1+2d/u$ groups by
Lemma~\ref{lem:copies}. The offsets in a group differ by less than $L$
and each match has length at least $L$. Lemma~\ref{lem:window}
therefore covers all edges of a group by at most three vertices.

Including the initially excluded rows, we delete from each BWT at most
\[
 \underbrace{2}_{\text{excluded rows}}+
 \underbrace{L-1}_{\text{short suffixes}}+
 \underbrace{3(1+2d/u)}_{\text{remaining edges}}
       =H+u+4+6d/u
\]
characters. To balance $u$ and $6d/u$, we choose
$u=1+\lfloor\sqrt{6d}\rfloor$. This gives at most $H+2\sqrt{6d}+5$
deletions on each side, also when $d=0$.
The retained label sequences agree. Indeed, we can
transform one order into the other by swapping adjacent inverted
pairs, all with equal labels. Restoring one character can add at most
two runs. The absolute difference in the numbers of runs is therefore
at most twice the deletion bound. For $r\le n$ we have
$\sqrt d\le\sqrt{n-r}+1$, and for $r=n+1$ we have $d=0$.
\end{proof}

\section{Lower bound on the additive sensitivity}\label{sec:match}

To increase $r$ when it is close to $n$, we want to eliminate
many equal adjacent pairs in the original BWT. We construct a
string for which changing the position of one block in lexicographic
order breaks one such pair at each of several levels. We first
use distinct separators to determine this order.
Appendix~\ref{sec:coding} gives a construction over a fixed alphabet
preserving the number of equal adjacent pairs.

Let $d'$ denote the number of equal adjacent pairs in the edited BWT. The change
in text length is $\delta_\circ=1,-1,0$ for insertion, deletion and
substitution, respectively. Since $d=n+\eta-r$, we have
\begin{equation}\label{eq:gain}
 d'=n+\eta+\delta_\circ-r(T'),\qquad
 r(T')-r=\delta_\circ+d-d'.
\end{equation}
For instance, in Table~\ref{tab:site} with an endmarker, $d=34-3=31$.
After insertion, deletion, and substitution, $d'$ is $27,25,24$, respectively.
Thus the increases are $5,5,7$. In the construction below we arrange that
all three operations at the same
position give the same $d'$. Thus the increases differ only by
$\delta_\circ$.

\subsection{The effect of moving one block in lexicographic order}\label{sec:move}

Consider blocks of the form $\zero^v a$, where $v\ge0$ is the
height and each block has a distinct separator $a>\zero$.
We list the heights in increasing order of the separators. For
each $u\ge0$, we call the rows starting with exactly $u$ zeros
the rows at \emph{level} $u$. To obtain their labels, we delete
all heights smaller than $u$ and replace heights equal to and
greater than $u$ by $+$ and $\zero$, respectively. Here each $+$
denotes a different preceding separator. Indeed, the rows starting
with $\zero^u a$ are ordered by $a$. We concatenate these sequences
of labels in decreasing order of $u$. With an endmarker there is
one additional initial row and the label of the first position
of the string is $\$$. Thus, for either convention, $d$ is the
number of occurrences of $\bits{00}$ in the BWT.

For instance, if the heights in separator order are $(1,0,2)$,
the three levels give $+$, $+\zero$, and $\zero{+}\zero$,
respectively. There is one equal pair, across the last two levels.

Fix $t\ge1$, $G\ge t$, and two lists $D,E$ of heights below $t$.
The text begins with a fresh character $\gamma$, followed by the
blocks of $D$, the blocks of $E$, and finally
\[
                         \zero^G g\,\zero^t x\,y .
\]
Choose the order of the characters, including a fresh $z$, to be
\[
 \zero<\gamma<\text{separators of }D<z<y<
                \text{separators of }E<g<x ,
\]
respecting the order within each list. The initial height list is
$(0,D,0,E,G,t)$. We insert $z$ before $x$, delete $x$, or replace
$x$ by $z$. At every positive level up to $t$, all three edits
move the entry of height $t$ from the right end to the position
between $D$ and $E$. At level zero, $y$ remains a separate
height-zero entry unless it takes over the height $t$ upon deletion.
Insertion also leaves a final height-zero entry for $x$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=0.58cm,y=0.52cm]
\foreach \x/\head in {0/Before,14/After substitution}{
  \node[smallB,font=\small\bfseries\sffamily] at (\x+4.0,1.50) {\head};
}
\foreach \i/\v in {-1/0,0/2,1/1,2/0,3/0,4/0,5/1,6/2,7/3,8/3}{
 \ifnum\i=8 \def\fg{rustB}\def\bg{paleB}\else\def\fg{inkB}\def\bg{coolB}\fi
 \draw[fill=\bg,draw=white] (\i,-3.9) rectangle ++(.95,\v+.95);
 \node[smallB,text=\fg] at (\i+.475,\v-3.43) {$+$};
 \ifnum\v>0 \foreach \j in {1,...,\v}{\node[smallB,text=\fg] at (\i+.475,\v-\j-3.43) {$0$};}\fi
}
\foreach \i/\v in {-1/0,0/2,1/1,2/0,3/3,4/0,5/0,6/1,7/2,8/3}{
 \ifnum\i=3 \def\fg{accentB}\def\bg{lightB}\else\def\fg{inkB}\def\bg{coolB}\fi
 \draw[fill=\bg,draw=white] (14+\i,-3.9) rectangle ++(.95,\v+.95);
 \node[smallB,text=\fg] at (14+\i+.475,\v-3.43) {$+$};
 \ifnum\v>0 \foreach \j in {1,...,\v}{\node[smallB,text=\fg] at (14+\i+.475,\v-\j-3.43) {$0$};}\fi
}
\foreach \u in {0,1,2,3}{\node[smallB,anchor=east] at (-1.30,\u-3.43) {$u=\u$};}
\draw[arrowB] (9.6,-1.85)--(12.3,-1.85);
\node[smallB,text=rustB] at (8.475,.46) {$x$};
\node[smallB,text=accentB] at (17.475,.46) {$z$};
\node[smallB] at (7.475,.46) {$g$};
\node[smallB] at (22.475,.46) {$g$};
\foreach \x in {-.525,13.475}{\node[smallB] at (\x,.46) {$\gamma$};}
\foreach \x in {3.475,18.475}{\node[smallB] at (\x,.46) {$y$};}
\end{tikzpicture}
\caption{The lists $D=(2,1,0)$ and $E=(0,1,2)$ with $G=t=3$.
Read each row from left to right, skipping blanks. Each $+$ is a
different label. At levels $2,1,0$ the last two zeros were
adjacent. The moved zero now has two nonzero neighbors. The number
of equal adjacent pairs falls from $8$ to $5$.}\label{fig:height}
\end{figure}

\paragraph{Counting across levels.}
For Figure~\ref{fig:height}, first consider the occurrences of
$\bits{00}$ within each level. Concatenating the levels adds one
more pair, since level $2$ ends in $\zero$ and level $1$ starts
with $\zero$. This pair survives the edit.
\[
\begin{array}{@{}lrrrrcc@{}}
\toprule
 &u=3&u=2&u=1&u=0&\text{Across levels}&\text{Total}\\
\midrule
 \text{Before}&0&1&2&4&1&8\\
 \text{After substitution}&0&0&1&3&1&5\\
\bottomrule
\end{array}
\]
Insertion and deletion give the same five pairs as substitution.
Before the edit, $\rc(T)=22-8=14$. By~\eqref{eq:gain} the gain
is $3+\delta_\circ$, namely $4,2,3$ for insertion, deletion and
substitution, respectively.
Appendix~\ref{sec:coding} will realize these same two height lists
using a fixed alphabet. Its encoding changes the length but preserves
the numbers of equal pairs.

\subsection{Two choices of the height sequences}

We give two choices of $D$ and $E$. For $G=t$, both eliminate $t$
equal adjacent pairs. Consecutive heights require only $O(t^2)$
characters. Powers of two require $O(2^t)$ characters but only
$t$ equal adjacent pairs to begin with.

Suppose first that $G=t$. At each level $0\le u<t$, the last
surviving entry of $D$ and the first of $E$ will both equal $u$.
Moving the zero from $x$ breaks one equal pair at the right end
and creates none at the new position. The extra height-zero
entries do not affect this argument. At positive levels below $t$
the first label is unchanged and the last is still zero.
Level $t$ has just two nonzero labels. Consequently \emph{exactly
$t$ equal pairs disappear} for each operation.

\paragraph{Consecutive heights.}
Take $t\ge2$ and
\[
               D=(t-1,t-2,\ldots,0),\qquad E=(0,1,\ldots,t-1).
\]
For each level $u<t$, let $s=t-1-u$. Before the edit, apart from the
two extra nonzero labels at level zero, the level reads
$\zero^s\,{+}\,{+}\,\zero^{s+2}$. There are
$\max\{s-1,0\}+s+1$ internal equal pairs. A further $t-2$ pairs
straddle levels, since level zero begins with the entry of
$\gamma$. Summing gives
\[
                d_0=t^2-1,\qquad n_{\rm sep}=t^2+3t+4 .
\]
Here $n_{\rm sep}$ is the length before padding and excludes the possible
endmarker. This choice uses only $3t+5+\eta$ runs and removes $t$
equal pairs.

\paragraph{Heights given by powers of two.}
For $t\ge1$, take $D=E=R_t$, where
\[
 R_t=(\nu_2(i))_{1\le i<2^t},\qquad
 \nu_2(i)=\max\{j:2^j\text{ divides }i\}.
\]
For instance, $R_3=(0,1,0,2,0,1,0)$. At level $u<t$ the surviving
indices are the positive multiples of $2^u$ below $2^t$.
Their labels alternate between $+$ and $\zero$, beginning and
ending with $+$. Thus the only equal pair at each such level is
the final pair, and no pair straddles levels. As
$\sum_{i=1}^{2^t-1}\nu_2(i)=2^t-1-t$, we have
\[
                         d_0=t,\qquad n_{\rm sep}=2^{t+2}.
\]
Thus each edit removes all $t$ equal pairs, giving a gain of order
$\log n$ even for $n-r=\Theta(\log n)$.

\paragraph{Adjusting the length and the number of runs.}
To increase $d$ by $e>0$, we choose $G=t+1+e$. Above level $t$ the
labels are now $+\,\zero^e$, giving $e-1$ equal pairs. Level $t$
reads $\zero\,{+}$ before the edit and $+\,\zero$ afterward.
Thus only the original BWT has an equal pair across levels $t+1$
and $t$. Level $t-1$ begins with $+$. In total we add $e$ old pairs and
$e-1$ new ones at a cost of $e+1$ characters. To increase the length
without changing $d$ or $d'$, we prepend distinct fresh characters
between $\zero$ and $\gamma$.

\Needspace{16\baselineskip}
\paragraph{From distinct separators to a fixed alphabet.}
Let $k$ be the length of each of $D$ and $E$. In Appendix~\ref{sec:coding}
we replace each of the $2k$ separators by two characters and add
one character where we cut a cyclic string. The length increases
from $n_{\rm sep}$ to $n_0=n_{\rm sep}+2k+1$, while $d$ and $d'$
remain unchanged. For instance, the text of Figure~\ref{fig:height}
has length 22. With $k=3$ the encoded text has length 29, and
each edit still reduces the number of equal pairs from 8 to 5.
The construction requires $k$ to be odd.
\begin{lemma}\label{lem:fixed}
Let $|\Sigma|\ge17$. For either choice of height sequences below,
there exists a string of length $n_0$ with $d_0$ pairs of equal
adjacent characters in its BWT such that each of the three
operations at the penultimate position eliminates exactly $t$
such pairs.
\[
 \begin{array}{c|c|c}
 \text{lists}&d_0& n_0\\ \hline
 \text{consecutive heights, odd }t\ge3 & t^2-1 &t^2+5t+5\\
 \text{powers of two, }t\ge1 & t & 6\cdot 2^t-1 .
 \end{array}
\]
For any integer $e\ge1$, we can also construct a string of length
$n_0+e+1$ with $d=d_0+e$ and $d'=d_0-t+e-1$ for all three operations
at the penultimate position. In either case, we can increase the length
by any nonnegative integer without changing $d$ or $d'$.
For $d=0$ and any sufficiently large $n$, there also exists a
string of length $n$ for which $d'=0$ for all three operations.
\end{lemma}
See Appendix~\ref{sec:coding} for the proof of Lemma~\ref{lem:fixed}.

\subsection{Proof of the additive bound}\label{sec:combine}

\begin{proof}[Proof of Theorem~\ref{thm:add}]
By~\eqref{eq:gain} and $d'\ge0$, the increase is at most
$\delta_\circ+d\le n-r+2$. For $r\le n-2$ this is $O(n-r)$.
The other two upper bounds follow from Theorems~\ref{thm:diff}
and~\ref{thm:upper}.

Let $c>0$ be a common lower-bound constant for all three edits
at the same site in Appendix~\ref{sec:binary}. We use the first applicable row.
\begin{center}
\small\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}lll@{}}
\toprule
Condition & Construction & Guaranteed increase\\
\midrule
$6\cdot 2^d-1\le n$ & Lemma~\ref{lem:fixed} with $d'=0$ & $d+\delta_\circ$ (exact)\\
$\log n/\log r\ge 2/c$ & Theorem~\ref{thm:main} & $\Omega(r\log n/\log r)$\\
$d\le\log^2 n$ & Powers of two & $\Omega(\log n)$\\
Otherwise & Consecutive heights & $\Omega(\min\{r,\sqrt{n-r}\})$\\
\bottomrule
\end{tabular}
\end{center}

For $6\cdot 2^d-1\le n$, Lemma~\ref{lem:fixed} gives
$d'=0$ (take $t=d$ if $d>0$). The increase $d+\delta_\circ$ is then
at least $(n-r)/2$ for $r\le n-2$. If the alphabet may grow with $n$, the construction
with distinct separators achieves $d'=0$ whenever $2^{d+2}\le n$.

When $\log n/\log r\ge 2/c$, the construction for Theorem~\ref{thm:main} gives, for all three edits,
\[
         r(T')-r\ \ge\ c\,\frac{r\log n}{\log r}-r
                  \ \ge\ \frac{c}{2}\,\frac{r\log n}{\log r}.
\]
In the remaining two cases, $6\cdot 2^d-1>n$ and
$\log n/\log r<2/c$. Hence $r>n^{c/2}$ and $r\log n/\log r=\Theta(r)$.

For $d\le\log^2 n$, we use powers of two with $t=\lfloor\log n\rfloor-4$
and $e=d-t>0$. Since $n_0\le n/2$ and $e+1=O(\log^2 n)$, we have
$n_0+e+1\le n$.

For $d>\log^2 n$, we use consecutive heights with the largest odd
$t\le\min\{r/16,\sqrt{n-r}\}$. Then $t\ge3$ for large $n$ and
$e=d-(t^2-1)>0$. The adjusted length is
\[
                t^2+5t+5+e+1=d+5t+7\le d+r-\eta=n .
\]
In both cases, Lemma~\ref{lem:fixed} and~\eqref{eq:gain} give a gain of
$t+1+\delta_\circ$ after padding to length $n$. This gives
$\Omega(\log n)$ and $\Omega(\min\{r,\sqrt{n-r}\})$, respectively.
Each construction uses one site for all three edits.
Appendix~\ref{sec:binadd} treats smaller alphabets.
\end{proof}
\paragraph{Comparison with the initial number of runs.}
By Theorem~\ref{thm:main} and $\mathrm{AS}_\circ/r=\mathrm{MS}_\circ-1$,
we have $\mathrm{AS}_\circ=\omega(r)$ exactly when $r=n^{o(1)}$.
For the second equivalence in Section~\ref{sec:as}, if $r=\omega(\sqrt n)$,
Theorem~\ref{thm:diff} gives $|\mathrm{AS}_\circ|=o(r)$.
Otherwise $r=O(\sqrt n)$ along a subsequence, so $n-r=\Theta(n)$
and~\eqref{eq:additive} holds even in binary. On this subsequence
$r\log n/\log r=O(\sqrt n)$, since it is at most $n^{1/4}\log n$
for $r\le n^{1/4}$ and at most $4r$ otherwise.
Hence $\mathrm{AS}_\circ=\Omega(r)$ on that subsequence.
\Needspace{18\baselineskip}
\section{Concluding remarks}
Taking the maximum over $r$ in Theorem~\ref{thm:main}, we obtain
the following corollary.

\begin{corollary}
For each single-character edit operation and either BWT convention,
the worst-case multiplicative sensitivity of $r$ over all strings
of length $n$ is $\Theta(\log n)$, even over a binary alphabet.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:upper} gives the upper bound. For the lower bound
use the strings of Appendix~\ref{sec:small} with $\rc=2$ or $\rs=3$,
which exist for every sufficiently large $n$.
\end{proof}

Over a binary alphabet, the additive bound is tight for
$n-r\ge14\sqrt{r\log r}$ (Theorem~\ref{thm:binadd}). It remains
open how far this range extends. Of particular interest is the case
$n-r=o(\sqrt{r\log r})$, where the original BWT has few equal
adjacent pairs.
Another open problem is to determine both sensitivities of $r$
under $k$ single-character edits.

\paragraph{Formal verification.}
The upper and lower bounds in Theorems~\ref{thm:main}, \ref{thm:add},
and~\ref{thm:binadd} have been formally verified in Lean~4.
The formalization establishes inequalities with explicit constants
using integer logarithms and integer square roots, from which the
stated asymptotic bounds follow.

\paragraph{Use of generative AI.}
The author formulated the research questions and guided the investigation.
OpenAI's ChatGPT obtained the main results of this paper and developed
the proofs and constructions with no human input on proof strategies
or techniques. In particular, ChatGPT derived the original proof of
Theorem~\ref{thm:diff} independently of Kociumaka's proof
sketch~\cite{Koc}. The author also used ChatGPT to draft the manuscript
and to develop the Lean~4 formalization.

\clearpage
\appendix

\section{Proof of the multiplicative lower bound}\label{sec:binary}

We encode $A$ of Lemma~\ref{lem:reference} by blocks of zeros ending in
$\one$ and recover the alternating labels by shifting starts (Figure~\ref{fig:path}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  gapid/.style={font=\small\sffamily,text=inkB,inner sep=1pt},
  phase/.style={font=\small\sffamily\bfseries,text=inkB,anchor=east},
  desc/.style={font=\small\sffamily,text=inkB,anchor=east}]
 \node[phase] at (0,0) {Integer rows};
 \node[desc] at (0,-.50) {Label};
 \node[phase] at (0,-1.60) {Block boundaries};
 \node[desc] at (0,-2.10) {Preceding bit};
 \node[phase] at (0,-3.26) {Three bits earlier};
 \node[desc] at (0,-3.76) {Preceding bit};
 \foreach \x/\a/\b/\l/\u/\c in
 {1.15/3567/3765/2/0/accentB,3.30/3601/3741/1/1/inkB,
  5.45/3736/3736/2/0/accentB,7.60/3741/3601/1/1/inkB,
  9.75/3765/3567/2/0/accentB}{
   \foreach \y/\id in {0/\a,-1.60/\b,-3.26/\b}{
     \draw[draw=\c!50,fill=\c!6,rounded corners=2pt] (\x-.87,\y+.25) rectangle (\x+.87,\y-.77);
     \node[gapid] at (\x,\y) {\id};
   }
   \node[text=\c] at (\x,-.50) {$\mathbf{\l}$};
   \node[text=inkB] at (\x,-2.10) {$\mathtt{1}$};
   \draw[arrowB,draw=\c] (\x,-2.40) -- (\x,-2.97);
   \node[text=\c] at (\x,-3.76) {$\mathtt{\u}$};
 }
 \draw[<->,draw=inkB,semithick] (.43,-1.05) --
 node[tagB,font=\footnotesize\sffamily,inner ysep=0pt,inner xsep=4pt]{reverse the order} (10.47,-1.05);
\end{tikzpicture}
\caption{Following the five rows of Figure~\ref{fig:crossing}.
The numbers identify rows by their original integer gaps throughout.
For example, row $3765$ goes from last to first. The shift preserves
the binary order and changes the label sequence from $\bits{11111}$
to $\bits{01010}$.}\label{fig:path}
\end{figure}

\subsection{Number of runs in the BWT of the encoded string}
For any integer $u\ge0$, let $Z(u)=\zero^u\one$. We call $u$ the
\emph{height} of the block $Z(u)$. The code is prefix-free, and $Z(u)<Z(v)$
if and only if $u>v$. For a concatenation $S$ of these blocks, sort
the rows starting at block boundaries. Let $H(S)$ be the sequence
of heights of the preceding blocks in this order, taken cyclically.

\begin{lemma}\label{lem:projection}
For any $u\ge0$, the substring of $\BWT(S)$ corresponding to the
rows beginning with $Z(u)$ is obtained from $H(S)$ by deleting
all heights smaller than $u$ and replacing heights equal to and
greater than $u$ by $\one$ and $\zero$, respectively. These
substrings occur in $\BWT(S)$ in decreasing order of $u$.
\end{lemma}
\begin{proof}
A block of height $v\ge u$ contributes a row starting at its last
$u+1$ bits. Removing the common prefix $Z(u)$ moves each start to the
next block boundary and preserves the relative order of the rows. The preceding
bit is $\one$ exactly when $v=u$.
\end{proof}

For instance, $S=Z(3)Z(1)Z(2)$ gives $H(S)=(2,1,3)$ and
$\BWT(S)=\bits{1}\,\bits{10}\,\bits{010}\,\bits{000}$ at levels $3,2,1,0$.

Let $A$ be the string of Lemma~\ref{lem:reference}. For
$G\ge M+3$, we define
\begin{equation}\label{eq:code}
              S= Z(G) Z(A[1]+1)\cdots Z(A[N-1]+1).
\end{equation}
Here $Z(G)$ plays the role of the largest symbol $M+1$ of $X$.
The rotations at block boundaries have the reverse of the order
in $X$. Reading~\eqref{eq:L} in reverse order and replacing symbols
by heights gives
\begin{equation}\label{eq:heights}
                  H(S)=M^P\cdots 1^P\,G\,(M+1)^{D-1}.
\end{equation}

\begin{lemma}\label{lem:initial}
For $M\ge1$, the string in~\eqref{eq:code} satisfies
\[
               \rc(S)=2M+2,\qquad
               \rs(S)=2M+3,\qquad
               \rs(S\zero)=2M+4.
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:projection} to~\eqref{eq:heights}. Height $G$
gives the initial $\one$, followed by at least one $\zero$ before
height $M+1$. At $M+1$ we obtain $\zero\one^{D-1}$, while the
initial ones at height $M$ continue the preceding run of ones.
At each of $M-1,\ldots,1$ a new run of ones appears, flanked by
zeros. At height $0$ all bits are zero. Thus there are $M+1$
runs of ones and the BWT begins with $\one$ and ends with $\zero$.

More generally, suppose the first block is uniquely tallest with a
lead of at least two. Then $S$ is the least rotation and no nonempty
proper suffix is a prefix, since that suffix reaches its first one
earlier. Consequently adding $\$$ preserves the order of the old
starts. It replaces the first bit $\one$ in the BWT by $\one\$$,
and the second old bit is $\zero$. This adds one run.
Finally, for any binary string $S$ ending in $\one$, the proof of
Giuliani et al.~\cite[Proposition~36]{GILRSU} gives
\begin{equation}\label{eq:zero}
                     \BWT(S\zero\$)=\zero\,\BWT(S\$).
\end{equation}
Indeed, the two shortest suffixes come first, and the other
suffixes keep their relative order. In a prefix comparison the
unmatched part of the longer old suffix before the marker contains
a one, so it exceeds $\zero\$$. Since $\BWT(S\$)$ starts with
$\one$, the initial $\zero$ adds one run.
\end{proof}

\subsection{Insertion, deletion, and substitution at the same position}
Since the last character of $A$ is $F[MP]=M-1$, we have
$S=WZ(M)$ for some string $W$. We edit the last $\zero$ of $Z(M)$. The strings
obtained by insertion, deletion, and substitution are as follows.
\begin{equation}\label{eq:three}
\begin{array}{rcll}
 W\zero^M\one &\longrightarrow& W\zero^{M-1}\one\zero\one
          &\text{insertion},\\
 W\zero^M\one &\longrightarrow& W\zero^{M-1}\one
          &\text{deletion},\\
 W\zero^M\one &\longrightarrow& W\zero^{M-1}\one\one
          &\text{substitution}.
\end{array}
\end{equation}
In the endmarker convention we may keep one extra final $\zero$
on both sides, always editing the same site.
Each new tail starts with $Z(M-1)$. To distinguish the preceding
blocks $Z(b+1)$ and $Z(b)$, we move both starts left by the length
of their common suffix $Z(b)$ (Figure~\ref{fig:binary}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.72cm,y=1cm]
\node[smallB,anchor=east] at (1.2,.8) {Height $3$};
\node[smallB,anchor=east] at (1.2,0) {Height $2$};
\foreach \y/\label in {.8/0,0/1}{
  \fill[paleB,rounded corners=2pt] (2.46,\y-.27) rectangle (3.40,\y+.27);
  \fill[lightB,rounded corners=2pt] (3.6,\y-.27) rectangle (8.43,\y+.27);
  \node[text=rustB] at (2.93,\y) {$\mathbf{\label}$};
  \foreach \x/\c in {4.35/0,6/0,7.65/1}
   \node[text=accentB] at (\x,\y) {$\mathtt{\c}$};
  \node at (2,\y) {$\cdots$};
  \node at (9.28,\y) {$\cdots$};
}
\node[smallB,text=rustB] at (2.93,1.46) {Label};
\node[smallB,text=accentB] at (6,1.46) {$Z(2)$};
\draw[inkB,dashed] (3.5,-.4)--(3.5,1.20);
\draw[inkB,dashed] (8.55,-.4)--(8.55,1.20);
\node[smallB,anchor=west] at (10,.8) {Inside $Z(3)$};
\node[smallB,anchor=west] at (10,0) {Last bit of the previous block};
\draw[arrowB] (8.55,-.60) -- node[tagB] {$3$ bits} (3.5,-.60);
\node[smallB,anchor=east] at (3.30,-.60) {New start};
\node[smallB,anchor=west] at (8.73,-.60) {Block boundary};
\end{tikzpicture}
\caption{Recovering the labels in Example~\ref{ex:records}.
Both rows start at the right dashed line. Moving three bits left
prepends $Z(2)$ in both cases. The preceding bit comes from inside $Z(3)$
for row $3765$ and from the previous block for row $3741$.}\label{fig:binary}
\end{figure}

\begin{lemma}\label{lem:transfer}
For each string $S'$ obtained by an operation in~\eqref{eq:three},
there exists a continuation $Q_1$ with $p_1\le(M-1)P$ such that
the rows of $S'$ starting at the blocks for $A[N-i]$,
$2\le i\le N-1$, occur in the reverse of the lexicographic order
of the corresponding $Q_i$. This holds for either BWT convention
with or without the extra final zero in the endmarker case.
For $t\ge2$ under~\eqref{eq:mainparam} and~\eqref{eq:ratio}, we have
\[
                      r(S')\ge 1+\max\{1,M-1\}(2t-2).
\]
\end{lemma}
\begin{proof}
\emph{Order at block boundaries.} Read the edited string from block boundaries, identifying a height $v$
with the integer $v-1$. With an endmarker, regard the final $\$$
or $\zero\$$ as one additional block represented by a new symbol
larger than all the integers used. Either of these tails is smaller
in bit order than every $Z(u)$, and for a fixed tail the blocks
form a prefix-free code. Thus lexicographic comparisons reverse when we pass
from the resulting symbol sequences to the bits.

\emph{Initial gap.} Take $Q_1$ to be the infinite sequence of symbols starting at the
first block of the modified tail. In all three cases that block has
height $M-1$, hence its symbol is $M-2$. At most $(M-1)P$ old rows
can start with a symbol at most $M-2$, including zero such rows
when $M=1$. This proves the rank condition. The subsequent
continuation is unrestricted.

\emph{Labels after the shift.}
For $M\ge2$ and a boundary $1\le b<M$, the preceding heights
of the rows in Lemma~\ref{lem:alternations} alternate between
$b+1$ and $b$. Shift each selected start $b+1$ bits to the left.
Both kinds of rows acquire the common prefix $Z(b)$. Inside
$Z(b+1)=\zero Z(b)$ the new label is $\zero$. At the start of
$Z(b)$ it is the final $\one$ of the previous block, which exists
even for the encoding of $A[1]$ since $Z(G)$ comes first.
For $M=1$, the preceding heights alternate between 1 and 2.
Moving two bits to the left prepends $Z(1)$ and gives alternating
labels beginning with $\one$.

Thus we retain the alternating subsequences, each in reverse
order. Since the prefixes $Z(b)$ for different boundaries are
prefix-free, the subsequences lie in disjoint intervals. Each
contributes at least $2t-2$ changes, proving the claimed bound.
\end{proof}

\Needspace{7\baselineskip}
\begin{example}\label{ex:measured}
For $M=4$, $t=3$, $P=1189$ and $s=204$ in Example~\ref{ex:records},
all edited tails begin with $Z(3)$. Hence $p_1\le3P$.
For $G=10$, the length of $S$ is $25\,009$ and
$\rc(S)=10$. Insertion, deletion and substitution give $46,44,46$
runs, respectively. The guaranteed lower bound in
Lemma~\ref{lem:transfer} is $1+3\cdot4=13$.
\end{example}

\subsection{Strings of length \texorpdfstring{$n$}{n} with
\texorpdfstring{$r$}{r} BWT runs}\label{sec:fitting}
In the main case we choose $M$ to attain $r$ and $G$ to attain $n$.

\begin{table}[!htb]
\centering\small
\caption{Use the first applicable row for $T=UaV$. In the endmarker cases below
the first row, append $\zero$ before $\$$ for even $r$. Paired entries correspond in order.}\label{tab:cases}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lll@{}}
\toprule
Case & Choice of string or parameters & $|V|$\\
\midrule
Either, $r>n^{1/8}$ & Edit the last character of any realizing string & $0$\\
Cyclic, odd $r$ & Inverse edit if $r>(n-1)^{1/8}$, else use $\$$ as a third character & $0,2$\\
Cyclic, even $r\ge4$ & $2M+2=r$ & $1$\\
Endmarker, $r\ge5$ & $2M+3=r$ (odd) or $2M+4=r$ (even) & $1,2$\\
Cyclic, $r=2$ & $A1$ with $N=n$ & $2$\\
Endmarker, $r=3,4$ & Reverse the alphabet of $A2$ for $N=n+1$ or $N=n$ & $1,2$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The case of large $r$.}
For $r>n^{1/8}$, let $T$ be any string of length $n$ with
$r(T)=r$, and let $T'$ be obtained by editing its last character.
Let $r'=r(T')$. Applying Theorem~\ref{thm:upper} to the inverse
operation, we obtain $r=O(r'\log n/\log(2+r'))$. Hence
$r'=\Omega(r/\log n)$, which implies $\log(2+r')=\Omega(\log n)$.
Substituting this into the above bound, we obtain $r'=\Omega(r)$.
This suffices since $\log n/\log r=O(1)$.
The same argument works for $r>(n-1)^{1/8}$, as needed in the
second row of Table~\ref{tab:cases}.

\Needspace{7\baselineskip}
\paragraph{Attaining the length with the initial block.}
First consider the binary alphabet. In the cyclic convention every
non-unary binary string has an even number of BWT runs. Its least rotation
starts at the beginning of a zero-run and its greatest rotation at
the beginning of a one-run. Their labels are therefore $\one$ and
$\zero$, respectively.

For even cyclic $r\ge4$ choose
$2M+2=r$. For the endmarker convention with $r\ge5$ choose $2M+3=r$ if $r$ is
odd, and $2M+4=r$ with one extra final zero if $r$ is even.
In each case $M\ge1$, $M=\Theta(r)$ and $M\le n^{1/8}$.
For $a$ and $U_j$ in Section~\ref{sec:many}, let
\[
   t=\left\lfloor\frac{\log n}{3\log a}\right\rfloor,\qquad
   P=U_{t+1},\qquad s=U_t .
\]
Since $a=\Theta(r)$ and $\log a\le(\log n)/8+O(1)$,
$t\ge2$ for sufficiently large $n$ and $t=\Theta(\log n/\log r)$.
We have $\gcd(P,s)=1$ and
$D=U_{t+1}+U_t\equiv(-1)^{t+1}\pmod M$, so $\gcd(D,MP)=1$.
Furthermore $R_j=U_{t+1-j}$ gives~\eqref{eq:ratio}.

Let $\iota$ be 1 if we append the extra zero and 0 otherwise.
The $P$ blocks of each height $1,\ldots,M$ and the $D-1$ blocks
of height $M+1$ in~\eqref{eq:code} give total length
\[
                (G+1)+PM(M+3)/2+(D-1)(M+2)+\iota .
\]
For $G=M+3$ this is $O(M^2P)=O(M^2 a^{t+1})=O(n^{17/24})$
since $a^t\le n^{1/3}$ and $M^2a=O(n^{3/8})$.
Increasing $G$ attains length $n$ exactly. By Lemmas~\ref{lem:initial}
and~\ref{lem:transfer} the initial BWT has $r$ runs, and each edited
BWT has at least
\[
     1+\max\{1,M-1\}(2t-2)=\Omega(r\log n/\log r)
\]
runs. One or two characters follow the edit site.

\subsection{A single boundary at a given length}\label{sec:small}

It remains to handle $\rc=2$ and $\rs\in\{3,4\}$ before treating
odd cyclic targets. We use $M=1$ and $a=6$ without the binary
encoding. This time we must choose $P,s$ so that $2P+s$ is exactly
a given length $N$.

\begin{lemma}[One boundary at a given length]\label{lem:smallcross}
For any sufficiently large $N$, there exist coprime integers
$P,s$ with $0<s<P$ and $2P+s=N$ satisfying the following property.
Let $X=A2$ and suppose that either $h=1$ and $p_1=0$, or $h=2$
and $p_2\le P$. For any such continuation $Q_h$, the sequence of
labels $A[N-i-1]$ of the rows $Q_i$, $3\le i\le N-2$, in
lexicographic order of the rows contains the subsequence
\[
                  0(10)^{t-1}, \qquad t=\lfloor(\log N)/32\rfloor .
\]
\end{lemma}

\begin{proof}
We first derive an interval of choices for $P$. Since $s=N-2P$,
the recurrence in~\eqref{eq:mainparam} gives
\[
 R_{j+1}=U_js-U_{j-1}P=U_jN-C_jP,\qquad C_j=2U_j+U_{j-1}.
\]
To obtain~\eqref{eq:ratio}, it suffices to have $R_{t+1}>0>R_{t+2}$.
Indeed, the recurrence $R_j=6R_{j+1}-R_{j+2}$ then gives
$R_j>4R_{j+1}>0$ by backward induction for $j=t,\ldots,0$.
The two sign conditions are equivalent to
\[
                   \frac{NU_{t+1}}{C_{t+1}}<P<\frac{NU_t}{C_t}.
\]
We show that the interval contains an integer coprime to $N$.
Since $U_t^2-U_{t-1}U_{t+1}=1$ by induction, its length is
$N/(C_tC_{t+1})\ge N/(9\cdot6^{2t+1})=\omega(N^{2/3})$.
If $N$ has $w$ distinct prime divisors, $w!\le N$ gives
$w=o(\log N)$. In any $\lfloor N^{2/3}\rfloor$ consecutive integers,
inclusion--exclusion gives at least $\lfloor N^{2/3}\rfloor 2^{-w}-2^w>0$
integers coprime to $N$, since each prime removes a fraction at most
$1/2$ in the product estimate and each rounding error is at most one.

For such a choice of $P$, we have $0<s<P$ by~\eqref{eq:ratio}
and $\gcd(P,s)=\gcd(P,N)=1$. Lemma~\ref{lem:alternations} now
gives the result, since visit 1 occurs at step 2 for $M=1$.
\end{proof}

\paragraph{Construction without the binary encoding.}
Since $y_1=P$ and $y_2=2P>D$, we have $A=U10$ for some string $U$.
Consider $U10f$ with $f\in\{1,2\}$. The three edits
at the displayed $1$ give
\[
   U\underline{1}0f
   \quad\longrightarrow\quad
   U010f,\qquad U0f,\qquad U00f ,
\]
in the order insertion, deletion, substitution. All three new tails
after $U$ start with $0$. Only $P$ rows of $A2$ start with $0$,
so $p_2\le P$ even when $f=1$. The selected starts and their
predecessors lie in $U$. Lemma~\ref{lem:smallcross} therefore gives
$\Omega(\log N)$ runs after each edit.

\paragraph{Two runs without an endmarker.}
Take $f=1$ and $N=n$. Replacing the unique $2$ in the last column
by $1$ leaves the stable matching unchanged. Indeed, the $2$
immediately follows the run of $1$'s in both columns. As $A1$ is
primitive by the coprimality of $P$ and $D$, the proof of
Lemma~\ref{lem:reference} gives $\BWT(A1)=1^D0^P$. The edited
position in $U101$ has two characters to its right.

\paragraph{Three or four runs with an endmarker.}
Take $f=2$ and map $2,1,0$ to $\$,\zero,\one$, respectively.
This reverses the row order and preserves the number of runs,
before and after each edit. The marker stays fixed. The binary
image $\overline A$ of $A$ ends in $\one$, as do the edited texts.
For $r=3$ take $N=n+1$. For $r=4$ take $N=n$ and append
a $\zero$ before the marker on both sides of each edit,
using~\eqref{eq:zero}. One or two text characters, respectively,
follow the edit site.
For $N=34$ and $P=13$, the case $f=2$ yields Table~\ref{tab:site}.

\paragraph{Completing the proof of Theorem~\ref{thm:main}.}
For odd cyclic $r\ge3$, a third character is available. Unless the
inverse edit argument applies, use the endmarker construction at
length $n-1$ with the marker as the smallest character. No extra
zero is needed, so the marker is the second character after the
edit site. For a unary input, at most two characters including
the marker can differ from the repeated character after an edit,
giving at most five runs. This completes the proof.

\section{Encoding the height sequences over a fixed alphabet}\label{sec:coding}

We prove Lemma~\ref{lem:fixed}. In Section~\ref{sec:move} distinct
separators determine the order of rows and ensure that consecutive
nonzero labels differ. We obtain both properties using two characters
per separator. The main issue is to realize the desired orders in
a single string.

\subsection{A permutation on pairs}\label{sec:pair}
In a list of characters, the \emph{stable rank} of an entry is its
rank after sorting by character and breaking ties by position.
For odd $k$, form a list of $2k$ characters over $a<b<c<d$ using
alternately the pairs $(a,c)$ and $(b,d)$, beginning with $(a,c)$.
The two entries in each pair can be exchanged independently.
The list always has distinct neighbors. The two stable ranks
of a pair are $i,i+k$ for some $1\le i\le k$. Indeed, the first
half of the sorted list contains the smaller member of each pair
and the second half contains the larger members in the same order.
\par For $k=3$, for instance, the list $(a,c,b,d,a,c)$ has stable ranks
$(1,4,3,6,2,5)$. Exchanging the first pair changes these ranks to
$(4,1,3,6,2,5)$. We will use such exchanges to join cycles.\par
Suppose some edges of a permutation are the stable-rank maps
from such lists, with each list mapping its own ordered set of
sources bijectively to its own set of targets. Exchanging the
entries of a pair swaps the two images and changes no other edge.
If the sources belong to different cycles this joins the cycles.
Thus it suffices that the undirected graph consisting of all
permutation edges and all allowed source pairs be connected.
Connectivity is preserved by each exchange, since the two sources
remain linked. If several cycles remain, a source pair joins two
of them.

For odd $k$ the edges $\{2j-1,2j\}$ and $\{j,j+k\}$, $1\le j\le k$,
connect all $2k$ vertices. Indeed, after identifying $j$ with $j+k$,
the first type connects all consecutive residues modulo $k$, since
the odd integers through $2k-1$ cover all residues.

\subsection{Two characters per separator}

Let $H=DE$, where each list has the same odd length $k$ as in
Lemma~\ref{lem:fixed}. Use $2k$ blocks $\zero^{H_j}s_jp_j$.
The alphabet order is
\[
  \lambda<\zero<\gamma<A_1<A_2<z<y<B_1<B_2<g<x
                        <C_1<C_2<C_3<C_4<u<v .
\]
Each $s_j$ is an $A$-letter for $D$ and a $B$-letter for $E$.
Each $p_j$ is a $C$-letter. We want the rows at $s_j$ to be ordered by
$j$. The block starts will then occur in order of decreasing $H_j$,
with ties by increasing $j$. Denote this permutation by $\pi$.
\par It remains to choose which $p$-letter follows each $s$-letter and
which block follows each $p$-letter. The two choices are coupled,
since the resulting sequence of blocks must form a single cycle.
\paragraph{Choosing the order of the blocks.}
Use vertices $S_1,\ldots,S_{2k}$ for the $s$-rows and
$P_1,\ldots,P_{2k}$ for the $p$-rows, each in the intended row
order. Assign their letters by sorting the pair lists of
Appendix~\ref{sec:pair} on $(A_1,A_2,B_1,B_2)$ and
$(C_1,C_2,C_3,C_4)$, respectively. Ignoring zeros, we specify
the preceding vertex of each vertex as follows.
\begin{enumerate}\setlength\itemsep{1pt}
\item For $S_{\pi(1)},\ldots,S_{\pi(2k)}$, take the $P$-vertices
whose indices are the stable ranks in the pair list of $C$-letters.
\item For $P_1,\ldots,P_{2k}$, take the $S$-vertices whose indices
are the stable ranks in the pair list of $A$- and $B$-letters.
\end{enumerate}
The first map connects $P_i$ and $P_{i+k}$ through a pair of
$S$-vertices whose images we may exchange. The second allows
exchanges on consecutive pairs of $P$-vertices. By
Appendix~\ref{sec:pair} these links connect all vertices, so
exchanges suffice to obtain one cycle.
\Needspace{9\baselineskip}
\paragraph{Reading the text from the cycle.}
The arrows point to predecessors, so we read the cycle against
the arrows and restore $\zero^{H_j}$ before each $S_j$.
Cut immediately after $P_1$ to obtain $W$. For now let $F$
be empty. The full text is
\begin{equation}\label{eq:fixedtext}
                 W\,\lambda F\gamma\,\zero^G g\,\zero^t x\,y .
\end{equation}
As in Section~\ref{sec:move}, insert $z$ before $x$, delete $x$,
or replace $x$ by $z$.

\paragraph{Verifying the order.}
Among equal $s$-letters, stable ranks give the intended order of the
following $P$-vertices. Among equal $p$-letters they give the intended
order of the following block starts. After the cut, $P_1$ is followed
by $\lambda$, preserving first place among rows of its letter.
Thus when two equal letters are compared we can continue the comparison
at their successors in the intended order. For block starts we first
compare the heights and then the $s$-rows. The comparison must reach
a mismatch, at the latest when one side reaches the unique $\lambda$.
This verifies the orders before and after each edit, for either BWT
convention.

\paragraph{Example.}
For $D=(2,1,0)$ and $E=(0,1,2)$ in Figure~\ref{fig:height},
$\pi=(1,6,2,5,3,4)$. Start with the stable ranks $(1,4,3,6,2,5)$
in both maps, as in Appendix~\ref{sec:pair}. We obtain four cycles,
\[
 (S_1\,P_1),\quad(S_6\,P_4),\quad
 (S_2\,P_3\,S_3\,P_2\,S_4\,P_5),\quad(S_5\,P_6).
\]
Exchanging the images of $S_1$ and $S_6$ joins the first two cycles.
Exchanging those of $S_2$ and $S_5$ joins the last two. Finally,
exchanging the images of $P_1$ and $P_2$ joins the two remaining
cycles. For example, the $C$-list is now
$(C_3,C_1,C_4,C_2,C_1,C_3)$, with stable ranks $(4,1,6,3,2,5)$.
These are the indices of the $P$-vertices in the second row below.
In each half of the table, the entry below a vertex is its predecessor.
\[
\begin{array}{@{}lcccccc@{}}
  \toprule
  \text{Vertex}&S_1&S_6&S_2&S_5&S_3&S_4\\
  \text{Predecessor}&P_4&P_1&P_6&P_3&P_2&P_5\\
  \midrule
  \text{Vertex}&P_1&P_2&P_3&P_4&P_5&P_6\\
  \text{Predecessor}&S_4&S_1&S_3&S_6&S_2&S_5\\
  \bottomrule
\end{array}
\]
To recover the block order, we follow the maps in reverse around
the cycle. Since $P_1$ lies below $S_6$ in the second row and $S_6$
lies below $P_4$ in the fourth, the next two vertices after $P_1$
are $S_6$ and $P_4$. Thus the first block after the cut is block 6.
Continuing in this way
gives the block order $(6,1,3,5,2,4)$ and hence
\[
 W=\underbrace{\bits{00}B_2C_3}_{6}\,
 \underbrace{\bits{00}A_1C_1}_{1}\,
 \underbrace{A_2C_2}_{3}\,
 \underbrace{\zero B_1C_4}_{5}\,
 \underbrace{\zero A_1C_3}_{2}\,
 \underbrace{B_1C_1}_{4}.
\]
The first block is $\bits{00}B_2C_3$ since $H_6=2$ and the letters
of $S_6$ and $P_4$ are $B_2$ and $C_3$, respectively. With $G=t=3$,
the text has length 29. As in Figure~\ref{fig:height}, each edit
reduces the number of equal adjacent pairs from 8 to 5.
\Needspace{9\baselineskip}
\subsection{Verifying the labels and adjusting the length}

At level $i$, a block with $H_j\ge i$ contributes a row starting with
$\zero^i s_j$. Its label is $\zero$ for $H_j>i$ and the letter preceding
the block for $H_j=i$. Thus the nonzero labels from the blocks in
decreasing level order form the pair list of $C$-letters, with one
entry replaced by $y$ or $\$$ at the cut. Consecutive entries differ.
The $P$-rows have the pair list of $A$- and $B$-letters as their
labels, again with unequal neighbors.

\Needspace{15\baselineskip}
For $t>0$, the marker row, if present, has label $y$, the $\lambda$-row
has a $C$-label, and the first zero row has label $\gamma$ or $g$.
The $\gamma$-row has label $\lambda$. The other rows outside the
blocks have the following labels in lexicographic order.
\[
\begin{array}{@{}lcccc@{}}
\toprule
 & z & y & g & x\\ \midrule
\text{Original}& - & x & \zero & \zero\\
\text{Insertion}&\zero& x & \zero & z\\
\text{Deletion}& - &\zero&\zero& -\\
\text{Substitution}&\zero& z &\zero& -\\ \bottomrule
\end{array}
\]
The rows for the $B$-letters occur between $y$ and $g$.
Thus the only equal adjacent pairs are $\bits{00}$, precisely
as in Section~\ref{sec:move}. The extra length is $2k+1$,
one character per separator and one $\lambda$. With $k=t$ or
$k=2^t-1$, this gives the two lengths in Lemma~\ref{lem:fixed}.
The choice $G=t+1+e$ for $e>0$ has the same effect as in
Section~\ref{sec:match}.

For $d=0$ use $D=E=(0)$ and $t=G=0$. The base length is nine.
The $\gamma$-row follows the $\lambda$-row, all block starts have
nonzero labels, and the tail letters have distinct predecessors
in each text. Thus $d'=0$ for all three edits as well.

\paragraph{Adding any number of characters.}
To add $8a+b$ characters with $0\le b<8$, prepend $2a$ entries
of height zero to each list and rebuild the permutation. The list
length remains odd. In the level calculation the only additions
are nonzero labels at level zero, after $\gamma$ and after $y$.
Even when $y$ has label $\zero$ after deletion, the first original
entry of $E$ already has height zero. Hence $d,d'$ are unchanged.

For the remaining $b$ characters choose the word $F$ of length
$b$ in the table below. Since $\gamma<u<v$, the rows starting
in $F$ are in suffix order. The second row gives their labels.
\[
\begin{array}{@{}lcccccccc@{}}
\toprule
 F&\varepsilon&u&uu&uvu&uvvu&uvvuu&uvvuuv&vuvvuuv\\
 \text{Labels}&\varepsilon&\lambda&u\lambda&v\lambda u&v\lambda vu&
 uv\lambda vu&vu\lambda uvu&vuvuv\lambda u\\
\bottomrule
\end{array}
\]
The $P$-rows end with an $A$- or $B$-label. The $\gamma$-row now
has label $\lambda$, $u$ or $v$, distinct from either neighboring
label. Hence no equal pair is gained or lost. This proves
Lemma~\ref{lem:fixed} using 17 characters, excluding the endmarker.
\Needspace{12\baselineskip}
\section{A binary construction away from the maximum number of BWT runs}\label{sec:binadd}

\begin{theorem}\label{thm:binadd}
Let $|\Sigma|\ge2$. For any sufficiently large $n$ and any
feasible $r$ satisfying
\[
                    n-r\ge 14\sqrt{r\log r},
\]
the bound in~\eqref{eq:additive} is tight for each operation.
The same string $T=UaV$ with $|V|\le2$ and the same character
$b\ne a$ suffice for the three lower bounds.
\end{theorem}

By Section~\ref{sec:combine} we need only consider $r$ at least a fixed
positive power of $n$. We first choose a suffix of a binary string
with many BWT runs to approach the desired number of runs from below. We then
add two runs at a time and lengthen the first block to reach $n$.
The example in Appendix~\ref{sec:choice} illustrates these three steps.

For an even cyclic target $R\in[r-2,r]$, we can afford $n-r$ extra
bits beyond $R$. Lemma~\ref{lem:dense} uses at most
$11\sqrt{R\log R}\le (11/14)(n-r)$ of them. This leaves at least
$(3/14)(n-r)$ bits for the blocks that adjust the number of runs
and the length.

\Needspace{12\baselineskip}
\subsection{A binary string with many BWT runs}

\begin{lemma}\label{lem:dense}
For any sufficiently large integer $R$, there exists a binary
string $F$ of length $L$ such that $R\le L<R+11\sqrt{R\log R}$
and $\rc(F)\ge R+2$. Moreover, $F$ is lexicographically smaller
than any of its nonempty proper suffixes, ends in $\one$, and
does not contain $\zero^{\lceil\log L\rceil+2}$ as a substring.
\end{lemma}
\begin{proof}
Let $D=\sqrt{R\log R}$ and choose $s$ so that $D\le 3^s<3D$.
Choose the least positive odd $p$ with $L=p3^s-1\ge R+5D$.
Consecutive odd values of $p$ give lengths differing by $2\cdot3^s<6D$,
so $L<R+11D$. Start from the proposed last column
$(\one\zero)^{L/2}$. Its stable-rank map takes $2i$ to $i$ and
$2i-1$ to $L/2+i$. The inverse is doubling modulo $L+1$ on
the nonzero residues.

Modulo $3^s$, doubling has $s+1$ cycles including zero.
Indeed, the order of $2$ modulo $3^j$ is $2\cdot3^{j-1}$ for
$j\ge1$. The exact power of $3$ dividing $4^{3^i}-1$ is
$3^{i+1}$ by induction using the binomial expansion after cubing.
Thus repeated doubling visits all invertible residues modulo
$3^j$ in a single cycle. Dividing a nonzero residue modulo $3^s$
by its exact power of $3$ reduces to this case. There is one
cycle for each such power and one for zero.

Fix one residue on a cycle modulo $3^s$. There are exactly $p$
residues modulo $p3^s$ reducing to it. Every cycle that projects to
the chosen cycle must visit at least one of these $p$ residues.
Distinct cycles are disjoint, so there are at most $p$ such cycles.
This gives at most $p(s+1)$ cycles in all.

As in Appendix~\ref{sec:pair}, allow an exchange within each
pair $(2i-1,2i)$. The graph is connected, since $2i-1$ is linked
to $2i$, which maps to $i$. Fewer than $p(s+1)$ exchanges make
one cycle, losing at most two runs per exchange. For sufficiently
large $R$, we have $pD\le p3^s=L+1\le 2R$ and
$2^{s+1}\le 2\cdot3^s<6D\le R$. Thus $p\le 2R/D$ and $s+1\le\log R$.
The number of runs in the resulting column is at least
\[
 L-2p(s+1)\ge L-4R\log R/D=L-4D\ge R+D\ge R+2.
\]

For clarity, a single cycle of the stable-rank map realizes a
primitive cyclic string. Follow the inverse map to the right and
read the sorted first column. Within each first-character class the
inverse map preserves order, giving sorted prefixes of every
length by induction. Equal infinite rows would occur in classes
of equal size permuted in order by the inverse map. The within-class
rank would then be invariant on the cycle, so the size is one.
Take the least rotation as $F$. It ends in $\one$ and has no proper
nonempty border. Indeed, a border would give a rotation starting
with that border followed by the least infinite row, strictly
smaller than the least row itself. Thus $F$ is smaller than every
nonempty proper suffix.

Finally, in every pair of the last column exactly one bit is zero.
The first pair begins with $\one$ since an initial $\zero$ would
fix rank one. If $c$ rows start with $\zero^j$, they form the
first $c$ ranks and at most $\lceil c/2\rceil$ start with
$\zero^{j+1}$ by backward extension. Once $c=1$ no row starts
with $\zero^{j+1}$. This proves the last assertion.
\end{proof}

\subsection{The number of runs before and after the edit}

Let $m,h,q$ be integers with $m\ge h\ge3$ and $q\ge1$.
Let $H_i=m+1+2i$ for $i\ge1$ and let $G\ge H_q+2$ be an integer.
Let $F$ be empty or end in $\one$, with no $\zero^h$.
We choose $F$ to approach the target number of runs, $q$ to add
two runs at a time, and $G$ to attain the desired length.

Let $Z(j)=\zero^j\one$. At each level from $h$ to $m$, the two
products below contribute adjacent $\one$'s to the BWT.
Each edit moves a $\zero$ between these two $\one$'s.
We consider the following string, where both products denote concatenation.
\begin{align*}
 S={}& Z(G)Z(H_q)\cdots Z(H_1)\bits{11}\, F\\
 &{}\cdot\left(\prod_{j=h}^{m} Z(j)\bits{10}\one^{j+1}\right)
       \left(\prod_{j=h}^{m} Z(j)\right)Z(m+1)\bits{11}.
\end{align*}
Call the indicated $Z(j)$ in the first product $R_j$ and the one
in the second product $L_j$. We edit the penultimate $\one$,
changing the final $\bits{11}$ to $\bits{011}$, $\one$, or
$\bits{01}$. In each case the final bit is still $\one$.

\Needspace{14\baselineskip}
\begin{lemma}\label{lem:adjust}
For any string $S'$ obtained from $S$ by one of the above three
operations, we have $\rc(S')-\rc(S)\ge 2m-4h-2$. Increasing $G$
leaves $\rc(S)$ unchanged. Increasing $q$ by one increases $\rc(S)$
by exactly two, provided that $G\ge H_{q+1}+2$.
\end{lemma}
\begin{proof}
At each level $h\le u\le m$, we sort the rows beginning with $Z(u)$
by what follows this common prefix.
The initial blocks except $Z(H_1)$ come first, since their following
heights exceed $m+1$. Next come $L_m,\ldots,L_u$ with following
heights $j+1$, then $R_u,\ldots,R_m$ with continuations
$\bits{10}\one^{j+1}\zero\cdots$. The two remaining blocks
$Z(m+1)$ and $Z(H_1)$ are followed by $\bits{11}$.
Only $L_u$ and $R_u$ have label $\one$, and they are consecutive.

After insertion or substitution, $Z(m+1)$ is followed by
$\bits{01}\cdots$, and after deletion by $\one Z(G)$, which begins
with $\bits{100}$. The continuations of $L_u$ and $R_u$ begin with
$\bits{00}$ and $\bits{101}$, respectively. Thus in all three
cases the row for $Z(m+1)$ lies between them. The labels
at level $u$ change as follows.
\[
 \zero^{q+m-u}\,\bits{11}\,\zero^{m-u+2}
  \quad\longrightarrow\quad
 \zero^{q+m-u}\,\bits{101}\,\zero^{m-u+1}.
\]
Both endpoints stay zero, so each level gains two runs.
For instance, if $m=7$, $h=3$, $q=2$, $G=14$, and $F$ is empty,
the row for $Z(m+1)$ moves from just after $R_7$ to just before
$R_6$ at level 6, changing $\bits{00011000}$ to $\bits{00010100}$.
The table identifies each row by the block in which it starts.
\[
\begin{array}{@{}lcccccccc@{}}
\toprule
\text{Before the edit}& Z(14)& Z(12)&L_7&L_6&R_6&R_7&\color{rustB}Z(8)&Z(10)\\
\text{Label}&\zero&\zero&\zero&\one&\one&\zero&\color{rustB}\underline{\zero}&\zero\\
\midrule
\text{After the edit}& Z(14)& Z(12)&L_7&L_6&\color{rustB}Z(8)&R_6&R_7&Z(10)\\
\text{Label}&\zero&\zero&\zero&\one&\color{rustB}\underline{\zero}&\one&\zero&\zero\\
\bottomrule
\end{array}
\]

\emph{The other levels.}
Levels above $m+1$ are unchanged. Level $m+1$ reads
$\zero^q\,\bits{10}$ in all four strings. The row for $Z(m+1)$
follows the first $q$ rows and precedes the row for $Z(H_1)$.
Before the edit, the continuation $\bits{11}Z(G)$ at $Z(m+1)$
comes before the continuation at
$Z(H_1)$, since the latter sees fewer than $h$ zeros after
$\bits{11}$ if $F$ is nonempty, and exactly $h$ otherwise.
After the edit, $\bits{01}\cdots$ and $\one Z(G)$
also lie between these two groups.

At levels below $h$, discard the last $h$ starts of $Z(m+1)$
and all starts in the short tail in each string. The remaining
low-level rows start before $Z(m+1)$ and keep their labels.
They also keep their relative order. Otherwise, in a comparison,
the first row to reach $Z(m+1)$ would match through
$\one\zero^{m+1}\one$. The preceding $\one$ is part of the comparison,
and no other maximal zero-run has length $m+1$.
We discarded $h+2$ old rows. Restoring them adds at most $2(h+2)$
runs, while restoring the new rows cannot decrease the number of runs.
The total gain is at least $2(m-h+1)-2(h+2)=2m-4h-2$.

\emph{Adjusting the initial number of runs.}
At levels at least $m+2$ the tallest block gives the first $\one$
and each $H_i$ gives an isolated $\one$ at the end of its level.
The intervening levels consist entirely of zeros. Increasing $G$
only lengthens the first zero-run. With $G\ge H_{q+1}+2$, inserting
$Z(H_{q+1})$ after $Z(G)$ gives one more isolated $\one$.

At levels $1\le u\le m+1$ the new row follows that of $Z(G)$,
adding a zero beside the first zero. At level zero, the last bit of $S$
comes first, followed by the final bits of $Z(G),Z(H_q),\ldots,Z(H_2)$.
This group of $q\ge1$ zero labels gains one more. The other rows
keep their order since the first to wrap around reaches the unique
tallest block before the changed part. Thus these levels give no further change.
\end{proof}

\Needspace{40\baselineskip}
\subsection{Choice of the parameters}\label{sec:choice}
\begin{proof}[Proof of Theorem~\ref{thm:binadd}]
Let $c$ be the constant in Section~\ref{sec:combine}.
As in that section, we may assume $\log n/\log r<2/c$.
Recall $n-r\ge14\sqrt{r\log r}$. We first construct a string of length
$n_*$ with an even number $R$ of cyclic BWT runs, where $r-2\le R\le r$ and $n_*-R\ge n-r$.
\[
\begin{array}{c|cc|l}
 \text{Target} & R & n_* & \text{Append to the binary string}\\ \hline
 \text{cyclic, even }r & r & n & \text{nothing}\\
 \text{endmarker, odd }r & r-1 & n & \$\\
 \text{endmarker, even }r & r-2 & n-1 & \zero\$\\
 \text{cyclic, odd }r & r-1 & n-1 & \text{a new smallest character}
\end{array}
\]
For $\rc$, an odd $r\ge3$ requires a third character. The lead of $G$ is at least two,
so the proof of Lemma~\ref{lem:initial} applies before and after each
edit. In all cases $|V|\le2$.

\emph{Approaching $R$ from below.}
For the string of length $L$ in Lemma~\ref{lem:dense}, let
$h=\lceil\log L\rceil+2$ and
$m=\lfloor\min\{R,\sqrt{n-r}\}/16\rfloor$. Then $h=O(\log r)=o(m)$.
With $q=1$, $G=m+5$ and $F$ empty, the text has
$B=3(m-h+1)+3$ zero-runs. Removing the $2B$ rows whose label
differs from their first bit leaves at most two BWT runs, so
$\rc(S)\le 2+4B\le12m<R$.

Let $b_a$ denote $\rc(S)$ when $F$ is the length-$a$ suffix of the
string in Lemma~\ref{lem:dense}. Then $b_0<R$. For $a=L$ the starts in $F$
retain their cyclic order.
If one suffix is a prefix of another, $Z(h)$ is smaller than
the remaining nonempty suffix, which reaches a one earlier.
This agrees with continuing at the least rotation. All other
comparisons are decided inside $F$. At most the first label
changes, so $b_L\ge\rc(F)-2\ge R$.

\Needspace{7\baselineskip}
\emph{Reaching $R$ exactly.}
Choose $a$ with $b_a<R\le b_{a+1}$. Such an $a$ exists since
$b_0<R\le b_L$, even if the sequence is not monotone.
To compare the two strings, discard the starts in the
$2m+12$ bits before $F$, the bit prepended to $F$ and the first bit
of the common remainder.
The remaining rows keep their labels and order, since the first
to wrap around reaches the unique tallest block $Z(G)$ before
the insertion site. Restoring at most $2m+14$ rows on each side
gives $b_{a+1}-b_a\le4m+28$.

Both $R$ and $b_a$ are even (Appendix~\ref{sec:fitting}).
For this suffix, Lemma~\ref{lem:adjust} fills the shortfall in steps
of two. Before each increment of $q$, raise $G$ by two to $H_{q+1}+2$.
Thus $q=1+(R-b_a)/2\le2m+15\le3m$ for $m\ge15$.

\emph{Fitting the length.}
With $G=m+2q+3$, $q\le3m$ and $m\ge15$,
\begin{align*}
 |S|-|F|&=q^2+(m+5)q+2m+10+\textstyle\sum_{j=h}^m(3j+5)\le 16m^2,\\
 |S|&\le R+11\sqrt{R\log R}+16m^2
       \le R+(11/14+1/16)(n-r)\le n_* .
\end{align*}
Raising $G$ fills the remaining length without changing the number of runs.
Each operation increases the number of runs by at least $2m-4h-2=\Omega(\min\{r,\sqrt{n-r}\})$.
This matches~\eqref{eq:additive} since $\log n/\log r=O(1)$ and
$\log n=o(\sqrt{n-r})$.
\end{proof}

\paragraph{Example.}
For a cyclic target $n=263168$ and $r=R=1024$, we have $s=5$,
$p=7$, and $L=7\cdot3^5-1=1700$, so $h=13$ and $m=32$.
We scan the pairs $(2i-1,2i)$ from left to right, exchanging their
images whenever the two positions belong to different cycles.
Then $b_{1159}=1016$, $b_{1160}=1024$, and $b_{1161}=1016$.
Thus $b_a$ need not be monotone. We choose $a=1159$ to illustrate
how four additional blocks make up the eight missing runs.
\[
\begin{array}{lrrrrrr}
 &\multicolumn{1}{c}{\text{Initial}}&\multicolumn{4}{c}{\text{Add one block at a time}}&
 \multicolumn{1}{c}{\text{Lengthen }Z(G)}\\ \hline
 q & 1&2&3&4&5&5\\
 G &37&39&41&43&45&260320\\
 |S| &2721&2761&2803&2847&2893&263168\\
 \rc(S)&1016&1018&1020&1022&1024&1024
\end{array}
\]
After insertion, deletion, and substitution, $\rc(S')$ is $1074$, $1070$,
and $1072$, respectively.

\end{document}